\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Goss's Riemann hypothesis for the full zeta function of curves of genus at most two over F2},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 29, 2026}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{theorem}{section}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Ki}{K_\infty}
\newcommand{\Kh}{K_\infty^{1/P_h}}
\newcommand{\Mv}{M^{\vee}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\Th}{\Theta}
\newcommand{\vt}{\vartheta}
\newcommand{\ord}{\operatorname{ord}}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\divv}{div}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rank}{rank}

\title[Goss's Riemann hypothesis in genus at most two over $\mathbb{F}_2$]{Goss's
Riemann hypothesis for the full zeta function\\ of curves of genus at most two
over $\mathbb{F}_2$}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Preprint, version 2, December 29, 2026}

\subjclass[2020]{Primary 11M38; Secondary 11G20, 14H40, 11R58}
\keywords{Goss zeta function, Riemann hypothesis in positive characteristic,
Newton polygon, Jacobian, theta divisor, Lang isogeny, Verschiebung,
supersingular curve}

\begin{document}

\begin{abstract}
Let $X$ be a smooth projective geometrically connected curve over $\F_2$ of
genus at most two, let $\infty$ be a rational point of $X$, and let $A$ be the
ring of functions on $X$ regular away from $\infty$.  For $n\in\Z_2$ let
$Z_n(u)=\sum_I\langle I\rangle^n u^{\deg I}$ be the Goss zeta function of $A$,
summed over all nonzero ideals $I$ of $A$.  We prove that there is a number
$N_X$ such that for every $n\in\Z_2$, ordering the zeros of $Z_n$ by
increasing absolute value, all zeros after the first $N_X$, counted with
multiplicity, are simple, have pairwise distinct absolute values and lie in
an explicit finite purely inseparable extension of the completion of
$\F_2(X)$ at $\infty$.
For ordinary curves this is contained in a theorem of
Kramer-Miller and Upton, and the principal-ideal analogue at positive integers
over prime fields in every genus is due to Qiu; the new cases are the
non-ordinary curves other than the supersingular elliptic curve treated by
Böckle, including those whose ring $A$ has class number greater than one, at
every $2$-adic weight.

In characteristic two the leading part of the class sum is a section on the
Jacobian $J$ whose zero divisor is $M^*\Th_*$, the pullback by the Lang
isogeny $M=1-F$ of a single translate $\Th_*$ of the theta divisor; the class
roots are trivialized on the cover defined by the dual isogeny $\Mv=1-V$.
A weight $n=\sum_ab_a2^a$ defines the formal point $Q(n)$ of $J$, the unique
preimage near the origin of $\sum_ab_aF^a\iota(\Xi)$ under $\Mv$, where
$\iota(\Xi)$ is the Abel image of the generic point,
and $Q(n)$ lies on $M^*\Th_*$ exactly when
$W(n)=MQ(n)$ lies on $\Th_*$.
For every marked curve of genus $g\ge1$ over $\F_2$ and every
$n\in\Z_2\setminus\Z_{\ge0}$ exactly one of two cases occurs: either
$W(n)\notin\Th_*$, the excess $v(C_{g+k}(n))-H_k(n)$ of the valuations of the
coefficients $C_d(n)$ of $Z_n$ over the genus-zero ordinates $H_k(n)$ is
constant for all large $k$,
and $Z_n$
satisfies the eventual Riemann hypothesis; or $W(n)\in\Th_*$, the excess is
at least $\lambda_{k+1}-\lambda_k$ for all large $k$, where
$\lambda_1<\lambda_2<\cdots$ are the powers of two occurring in the binary
expansion of $n$, and this expansion is eventually periodic.
In genus one and two the weights $n\in\Z_2\setminus\Z_{\ge0}$ with
$W(n)\in\Th_*$ are classified: up to isomorphism they occur for exactly one
marked curve,
$y^2+y=x^5+x+1$ with its point at infinity, at the weights $n=-3\cdot 2^r$.
At $n=-3$ the leading class sum vanishes identically and the Newton polygon
shifts by one index, $v(C_{2+k}(-3))=2^{k+3}-3k-6$ for $k\ge 2$; this shows
that the subcurvature estimate, that the excess is less than
$\max(1,\lfloor H_{k-1}(n)/3\rfloor)$ for all large $k$, fails, and nine
exceptional zeros suffice on this curve for every weight.
Over every prime field we show that for every $n\in\Z_p\setminus\Z_{\ge0}$
this excess is either eventually constant or at least $\tfrac49$ of the
preceding genus-zero ordinate.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The Goss zeta function}
Let $\F_q$ be a finite field of characteristic $p$, let $X/\F_q$ be a smooth
projective geometrically connected curve of genus $g$, and let $\infty\in
X(\F_q)$ be a rational point.  Let $K=\F_q(X)$, let $A$ be the ring of
functions on $X$ regular away from $\infty$, let $\pi\in K$ be a uniformizer
at $\infty$, and let $\Ki=\F_q((\pi))$, with valuation $v$ normalized by
$v(\pi)=1$.  Goss attached to every nonzero ideal $I$ of $A$ a $1$-unit
$\langle I\rangle$ in a finite extension of $\Ki$, extending the map $a\mapsto
\pi^{\deg a}a/\mathrm{sgn}(a)$ on principal ideals, and defined the zeta
function
\begin{equation}\label{eq:zeta}
Z_n(u)=\sum_{d\ge 0}C_d(n)\,u^d,\qquad
C_d(n)=\sum_{\deg I=d}\langle I\rangle^{n},\qquad n\in\Z_p,
\end{equation}
the sum running over all nonzero ideals of $A$ of degree $d$
\cite[\S8.2]{Goss-book}, \cite[\S2]{Goss-RH}, \cite[Definitions~1.2--1.3 and \S2.2]{KMU}.
In Goss's variables $(x,y)$, with $I^{(x,y)}=x^{\deg I}\langle I\rangle^{y}$ and
$\zeta_A(x,y)=\sum_I I^{-(x,y)}$, this is $\zeta_A(x,y)$ with $u=x^{-1}$ and
$n=-y$.  For $q=p$ and fixed $n$ the series $Z_n$ is entire in $u$, and its
zeros are read from its Newton polygon (\S\ref{subsec:digits}).

The analogue of the Riemann hypothesis concerns the absolute values of these
zeros.  Wan proved that for $A=\F_p[\theta]$ the zeros are simple, lie in
$\Ki$ and have distinct absolute values \cite{Wan}; Diaz-Vargas gave a second
proof for $\F_p[\theta]$ \cite{DiazVargas96}, and Sheats extended it to
$\F_q[\theta]$ \cite[Theorem~1.1]{Sheats}, building on Poonen's case $q=4$
\cite[Introduction]{Sheats}, \cite[\S2]{Goss-RH}.
Goss formulated the question for general $A$ \cite[\S2, Conjectures~5 and~7]{Goss-RH}.  In positive
genus finitely many exceptional zeros must be allowed; Example~\ref{ex:double}
gives a double zero.  Böckle determined the zeros completely for the
supersingular elliptic curve $y^2+y=x^3+x+1$ over $\F_2$, whose ring $A$ has
class number one: the distribution agrees with that of the affine line except
that the smallest absolute value occurs twice \cite{Boeckle}.

\subsection{Prior results in positive genus}\label{subsec:prior}
Two theorems govern this paper's place in the literature, and we state them
plainly.

\emph{Qiu's theorem.}  For the principal-ideal (Goss--Thakur) zeta function,
the sum over the positive elements $a\in A_{+,d}$ of $a^n$ at a fixed positive
integer $n$, Qiu proved in her thesis \cite[Theorem~3.1.1]{Qiu} the following:
if $q=p$, in every genus, or if $q\ne p$ and $g\le (p+q)/2$, then the break
points of the Newton polygon are the Weierstrass non-gaps $\varphi_i$, the
slopes are given by greedy elements and increase strictly, and all zeros
except the $\varphi_m$ zeros of lowest valuation ($m\le g$) are simple with
pairwise distinct valuations.  The principal-ideal version of the
Riemann hypothesis in every genus over prime fields, at positive integers
$n$, is therefore Qiu's.
The Goss and the Goss--Thakur zeta functions agree
exactly when $A$ has strict class number one \cite[\S3.6]{Qiu}.

\emph{The theorem of Kramer-Miller and Upton.}  For every \emph{ordinary}
curve, over any finite field and for any degree of $\infty$, Kramer-Miller
and Upton determined the absolute values of all zeros of the full Goss zeta
function, for every $y\in\Z_p$ \cite[Theorem~1.5]{KMU}.  When $\infty$ is
rational, \cite[Theorem~1.5, (3)]{KMU} says that exactly $g$ zeros, counted
with multiplicity, have the smallest absolute value, and all other zeros are
simple with pairwise distinct absolute values.  For non-ordinary curves they state an expected form
\cite[Remark~1.6]{KMU}.
For rational $\infty$, in that form all but $g$ of the zeros have exactly
the absolute values of the genus-zero case.  For infinite words $n$ over
$\F_2$, Theorem~\ref{thm:dichotomy}(1) gives this for the eventual zeros
whenever $W(n)\notin\Th_*$, but not in general: on the non-ordinary curve
$y^2+y=x^5+x+1$ at $n=-3\cdot2^r$, Theorems~\ref{thm:resonant}
and~\ref{thm:ordinate}, with the Frobenius-scaled formula after
\eqref{eq:A}, shift the genus-zero ordinates by one index, which is
incompatible with the form expected in \cite[Remark~1.6]{KMU}; the eventual
simplicity of the zeros survives.
Dupuy reports computations at positive integers $n$ on the
class-number-one curve $y^2+y=x^5+x^3+1$ that also disagree with that form
\cite[Computational evidence~7.14]{Dupuy}.

The present paper concerns the full zeta function \eqref{eq:zeta}, a sum
over \emph{all} ideals, at \emph{every} weight $n\in\Z_2$.  What is new is
the treatment of the non-ordinary curves other than Böckle's curve
$y^2+y=x^3+x+1$ above, including the class sum over an ideal class group of
order greater than one, which is where the difficulty lies.
For ordinary curves our Theorem~\ref{thm:main} is contained in
\cite[Theorem~1.5]{KMU}, and in genus zero it is the theorem of Wan,
Diaz-Vargas, Poonen and Sheats.

\subsection{Main results}
Put $h=\#\Pic^0_X(\F_q)$, the class number of $A$, and $P_h=p^{v_p(h)}$.
Every $\langle I\rangle$ lies in $\Kh=\F_q((\pi^{1/P_h}))$
(Section~\ref{sec:setting}), so the coefficients $C_d(n)$ do too.
A $2$-adic integer is an \emph{infinite word} if it has infinitely many
nonzero binary digits, that is, if it is not a nonnegative integer.

\begin{mainthm}[uniform eventual Riemann hypothesis]\label{thm:main}
Let $X/\F_2$ be a smooth projective geometrically connected curve of genus
$g\le 2$, with any rational marked point $\infty$.  There is a bound $N_X$,
independent of $n\in\Z_2$, such that, ordering the zeros of $Z_n$ by
increasing absolute value, all zeros after the first $N_X$ \textup{(}counted
with multiplicity\textup{)} are simple, have pairwise distinct absolute
values and belong to $\Kh$.

A bound is supplied by Lemma~\ref{lem:uniform} and \eqref{eq:KX} in the
non-resonant cases, by the sorted formula or the generic-class count in the
elementary cases \textup{(}Section~\ref{sec:elementary}\textup{)}, and by
$N_X=9$ on the resonant curve of Theorem~\ref{thm:resonant}.

For infinite words $n$ in this genus range, the subcurvature estimate
\textup{(}Definition~\ref{def:subcurv}\textup{)} holds except in the
following case, up to marked isomorphism:
\[
X:\ y^2+y=x^5+x+1,\qquad \infty=O,\qquad n=-3\cdot 2^r\quad (r\ge 0),
\]
where $O$ is the point above $x=\infty$.  In that case the replacement
formula is the Frobenius-scaled version of \eqref{eq:A}.
\end{mainthm}

In the cases treated by Lemma~\ref{lem:uniform} the constant $U_X$ in its
proof, and with it $N_X$, comes from a compactness argument and is not made
explicit.

\begin{mainthm}[the resonant curve]\label{thm:resonant}
On $X:\ y^2+y=x^5+x+1$ over $\F_2$, marked at its unique point $O$ above
$x=\infty$, for every $n\in\Z_2$ all Newton edges of $Z_n$ after degree nine
have horizontal length one.  Thus after at most nine zeros, counted with
multiplicity, the zeros are simple, have distinct absolute values, and belong
to $\F_2((\pi))$.  The subcurvature estimate, on the other hand, fails
precisely at the infinite weights $n=-3\cdot 2^r$, $r\ge 0$.
\end{mainthm}

On this curve $h=3$ and the Jacobian is supersingular, so neither
\cite{KMU} nor \cite{Qiu} applies to the full zeta function.  At $n=-3$,
whose binary word is $1011111\cdots$, we find
\begin{equation}\label{eq:A}
v\bigl(C_{2+k}(-3)\bigr)=H_{k+1}(-3)+1=2^{k+3}-3k-6\qquad(k\ge 2),
\end{equation}
where $H_k$ is the genus-zero ordinate \eqref{eq:Hk}; the generic ordinate
$H_k(-3)$ is replaced by the next one (Theorem~\ref{thm:ordinate}).  Since
$C_d(2n)=C_d(n)^2$ in characteristic two, the Frobenius-scaled version of
\eqref{eq:A} in Theorem~\ref{thm:main} is
$v(C_{2+k}(-3\cdot2^r))=2^r(2^{k+3}-3k-6)$ for $k\ge2$.

The mechanism is the following dichotomy, valid for every curve over $\F_2$.
Let $J$ be the Jacobian of $X$, $F$ and $V$ its Frobenius and Verschiebung,
$M=1-F$ the Lang isogeny and $\Mv=1-V$ its dual.  An infinite binary word
$n=\sum b_a2^a$ defines a formal point $Z(n)=\sum_a b_aF^a\iota(\Xi)$ of $J$
near the origin, where $\iota(\Xi)$ is the Abel image of the generic point;
put $W(n)=M(\Mv)^{-1}Z(n)$ (Section~\ref{subsec:formal}).

\begin{mainthm}[binary subcurvature dichotomy]\label{thm:dichotomy}
Let $X/\F_2$ be a marked curve of genus $g\ge 1$, and let $\Th_*$ be the
translate of the theta divisor of Theorem~\ref{thm:duallang}.  For every
infinite binary word $n$ exactly one of the following holds.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $W(n)\notin\Th_*$.  Then $v(C_{g+k}(n))=H_k(n)+E_X(n)$ for all large
$k$, for a finite constant $E_X(n)\ge 0$.  In particular the subcurvature
estimate holds, and so does the eventual Riemann hypothesis for $Z_n$.
\item $W(n)\in\Th_*$.  Then $v(C_{g+k}(n))-H_k(n)\ge\lambda_{k+1}-\lambda_k$
for all large $k$, where $\lambda_1<\lambda_2<\cdots$ are the nonzero binary
digits of $n$, read as powers of two.  In particular the subcurvature
estimate fails at every sufficiently large index.  In this case the word of
$n$ is eventually periodic.
\end{enumerate}
\end{mainthm}

Over an arbitrary prime field a weaker but uniform statement holds without
any geometry.

\begin{mainthm}[prime-field gap dichotomy]\label{thm:prime}
Let $q=p$ be prime, let $X/\F_p$ be a curve with a rational point $\infty$,
and let $n\in\Z_p$ be an infinite word.  The normalized limiting class
expression $\cT(n)$ of \eqref{eq:primelimit} exists.  If $\cT(n)\ne0$, the
excess $v(C_{g+k}(n))-H_k(n)$ is eventually constant.  If $\cT(n)=0$, the
excess is at least $\tfrac49H_{k-1}(n)$ for every sufficiently large $k$, and
at least $\tfrac12H_{k-1}(n)$ when $p=2$.  In particular there is no
intermediate regime in which cancellation makes the excess unbounded but
still $o(H_{k-1}(n))$.
\end{mainthm}

\subsection{The subcurvature estimate and its failure}
For $q=2$ the excess $e_k(n)=v(C_{g+k}(n))-H_k(n)$ is nonnegative, and the
genus-zero ordinates have second differences
$H_{k+1}-2H_k+H_{k-1}=\lambda_{k+1}>H_{k-1}$.  So the eventual Riemann
hypothesis would follow from an estimate $e_k(n)<\tfrac13H_{k-1}(n)$ for all
large $k$ (Proposition~\ref{prop:sufficient}).  Theorem~\ref{thm:dichotomy}
shows that this estimate holds exactly off one fixed divisor, and
Theorem~\ref{thm:resonant} shows that the divisor is met.  The estimate is
therefore not a route to the Riemann hypothesis in general, although in
genus at most two the Riemann hypothesis itself survives
(Theorem~\ref{thm:main}).  By Theorem~\ref{thm:prime}, replacing $\tfrac13$ by
any positive constant at most $\tfrac12$ does not change the set of weights at
which the estimate holds.

\subsection{Organization}
Section~\ref{sec:setting} fixes conventions and the class coordinates.
Section~\ref{sec:binary} computes the leading class sums over $\F_2$.
Section~\ref{sec:duallang} constructs the dual Lang divisor and proves
Theorem~\ref{thm:dichotomy} except for its periodicity clause, which is
proved in Section~\ref{sec:periodic}.  Sections~\ref{sec:resonant}
and~\ref{sec:near} treat the resonant curve, and Section~\ref{sec:count}
proves Theorem~\ref{thm:resonant}.  Section~\ref{sec:genus2} proves
Theorem~\ref{thm:main}, and Section~\ref{sec:prime} proves
Theorem~\ref{thm:prime}.

\begin{example}\label{ex:double}
Let $X:\ y^2+y=x^3+x+1$ over $\F_2$, marked at its point at infinity.  Then
$X(\F_2)=\{\infty\}$, so $h=1$, and every ideal of degree $d$ is $(f)$ for a
unique $f\in A$ with pole order $d$ at $\infty$.  There is no such $f$ of
degree one; in degree two they are $x$ and $x+1$; for $d\ge3$ they form an
affine space of dimension $d-1\ge2$ over $\F_2$, whose elements sum to zero.
Since the residue field is $\F_2$, $\langle(f)\rangle=\pi^{\deg f}f$, so at
$n=1$ we get $C_2(1)=\pi^2(x+x+1)=\pi^2$ and $C_d(1)=0$ for $d\ne0,2$, and
$Z_1(u)=1+\pi^2u^2=(1+\pi u)^2$.
\end{example}

\subsection*{Version 2}
This version writes out the proofs of the standard facts it uses: the
divisor of the evaluation determinants (J4) and three properties of the
theta divisor in Section~\ref{sec:duallang}, heights on constant abelian
varieties and stabilizers of subvarieties in Section~\ref{sec:periodic}, the
Newton polygon theorem for entire series, and the branch configurations in
genus two; it also gives exact references for the results cited.  The
hypothesis of Lemma~\ref{lem:christol} is corrected: the point $R$ is now
required to be $K$-rational, as it is in both applications, and the
paragraph after its proof shows that the lemma is false without such a
hypothesis.  Theorem~\ref{thm:ordinate} is extended from $k\ge6$ to $k\ge2$.
The diagonal part of (J4) is now identified as the sum of the big diagonals.
No other result is changed.  The abstract now states the classification of
the weights $n$ with $W(n)\in\Th_*$, as Theorems~\ref{thm:main}
and~\ref{thm:dichotomy} together do, for the
weights that are not nonnegative integers; at a nonnegative integer $n$ the
point $W(n)$ can lie on $\Th_*$, for instance $W(0)=0$.
The abstract also states Theorem~\ref{thm:dichotomy}, states
Theorem~\ref{thm:main} with the zeros ordered by absolute value, and no
longer counts Böckle's curve among the new cases.
Remark~\ref{rem:direct} now describes its computation, and the program is
given in the ancillary files.
Remark~\ref{rem:pointcounts} now carries a proof, and
Section~\ref{subsec:prior} compares the results with the form expected in
\cite[Remark~1.6]{KMU}.

\section{Setting and class coordinates}\label{sec:setting}

\subsection{Conventions}
Throughout, $X$, $\infty$, $K$, $A$, $\pi$, $\Ki$ and $v$ are as in the
introduction, and $q=p$ is prime from Section~\ref{sec:binary} on (and
$q=2$ until Section~\ref{sec:prime}).  Let $J=\Pic^0_X$ be the Jacobian,
$H=J(\F_q)$, $h=\#H$ and $P_h=p^{v_p(h)}$.  Since $\infty$ is rational,
$D\mapsto D-(\deg D)\infty$ identifies the class group of $A$ with $H$.  Let
$\iota:X\to J$, $P\mapsto[P-\infty]$, be the Abel map based at $\infty$, and
let $\Xi\in X(K)\subset X(\Ki)$ be the generic point.  As a $\Ki$-point,
$\Xi$ reduces to $\infty$, so $\iota(\Xi)$ is a point of the formal group
$\widehat J$ of $J$ at the origin.

\subsection{Goss's ideal units}
The residue field of $\Ki$ is $\F_q$.  Every $a\in\Ki^\times$ is uniquely
$a=\zeta\pi^{-\deg a}w$ with $\zeta\in\F_q^\times$ and $w$ a $1$-unit; for a
principal ideal $(a)$ of $A$ put $\langle(a)\rangle=w$, the normalization by
the sign $\zeta$ being part of the choice of $\pi$.  For an arbitrary nonzero
ideal $I$, the ideal $I^h$ is principal, and $\langle I\rangle$ is the unique
$1$-unit $h$-th root of $\langle I^h\rangle$ in $\Kh$: the prime-to-$p$ part of
the root is unique in the $1$-units of $\Ki$, and the $P_h$-th root is
purely inseparable.  The $1$-units of the complete field $\Kh$ form a
$\Z_p$-module, so $\langle I\rangle^n$ is defined for $n\in\Z_p$.
This is Goss's extension of $\langle\cdot\rangle$ to all ideals
\cite[\S8.2]{Goss-book}, \cite[\S2]{Goss-RH}; see also
\cite[\S2.2.1--2.2.2, Lemmas~2.3 and~2.11]{KMU}.

\subsection{Class coordinates}
Choose divisors $D$ of degree $0$ supported away from $\infty$ representing
the $h$ classes of $H$, and functions $\alpha_D\in K$ with
\[
\divv(\alpha_D)=hD,\qquad \alpha_D(\infty)=1 ,
\]
and let $\gamma_D\in\Kh$ be the $1$-unit $h$-th root of $\alpha_D$.  An
ideal $I$ of degree $d$ in the class of $D$ corresponds to an effective
divisor $E=D+d\infty+\divv(f)$ supported away from $\infty$, with $f\in
L(D+d\infty)$ of pole order exactly $d$ at $\infty$; if $q=2$, $f$ is unique,
and in general it is unique up to $\F_q^\times$, and we normalize it to be
monic.  Then $I^h=(\alpha_Df^h)$, and uniqueness of $1$-unit roots gives
\begin{equation}\label{eq:unit}
\langle I\rangle=\pi^d\gamma_D f .
\end{equation}
Choose a nested monic basis $f_{D,0},f_{D,1},\dots$ of the spaces
$L(D+m\infty)$, $m\ge0$, with pole orders $a_{D,0}<a_{D,1}<\cdots$.  By
Riemann--Roch, $a_{D,i}\le g+i$ for all $i$ and $a_{D,i}=g+i$ for $i\ge g$.
Put
\[
\delta_{D,i}=g+i-a_{D,i}\ge0,\qquad \delta_{D,i}=0\ (i\ge g).
\]
For $k\ge g$ and $d=g+k$ the monic functions of pole order $d$ in
$L(D+d\infty)$ are exactly
\begin{equation}\label{eq:monics}
f_{D,k}+\sum_{i<k}t_if_{D,i},\qquad t_i\in\F_q .
\end{equation}
Write $C_{D,d}(n)$ for the sum of $\langle I\rangle^n$ over the ideals of
degree $d$ in the class of $D$, so that $C_d(n)=\sum_DC_{D,d}(n)$.

\subsection{The digit expansion}\label{subsec:digits}
In this subsection and from Section~\ref{sec:binary} on, $q=p$.
Write $n\in\Z_p$ in base $p$ and regard a digit $c$ at position $j$ as $c$
\emph{atoms} of value $p^j$.  For $k\ge g$ put
$u_{D,i}=\pi^{d}\gamma_Df_{D,i}$ for $i\le k$, so that $u_{D,k}$ is a $1$-unit
and $v(u_{D,i})=k-i+\delta_{D,i}$ for $i<k$.  By \eqref{eq:unit} and
\eqref{eq:monics}, $\langle I\rangle=u_{D,k}+\sum_{i<k}t_iu_{D,i}$, and
\[
\langle I\rangle^n=\prod_{\text{atoms }\lambda}
\Bigl(u_{D,k}^{\lambda}+\sum_{i<k}t_iu_{D,i}^{\lambda}\Bigr),
\]
because $\lambda$ is a power of $p$ and $t_i^\lambda=t_i$.  Expanding the
product assigns each atom to a \emph{bin} $i\in\{0,\dots,k\}$; bins $i<k$ are
\emph{required} and bin $k$ is the \emph{residual} bin.  The variable $t_i$
then occurs to the power $m_i$, the number of atoms in bin $i$, and
$\sum_{t\in\F_p}t^{m}=-1$ if $m>0$ and $(p-1)\mid m$, and $0$ otherwise.  Only
finitely many atoms can lie in required bins in a term of bounded valuation,
so the expansion converges, and
\begin{equation}\label{eq:allocation}
C_{D,g+k}(n)=\sum_{\mathbf a}\kappa_{\mathbf a}\,u_{D,k}^{\,n-|\mathbf a|}
\prod_{i<k}u_{D,i}^{\,a_i},
\end{equation}
where $\mathbf a$ runs over the allocations in which every required bin
receives a positive multiple of $p-1$ atoms, $a_i$ is the total value of the
atoms in bin $i$, $|\mathbf a|=\sum_{i<k}a_i$, and $\kappa_{\mathbf a}\in\F_p$
is a product of the signs $-1$ and of multinomial coefficients, which are
nonzero modulo $p$ because each digit is at most $p-1$ (Lucas).  A term has
valuation $\sum_{i<k}(k-i+\delta_{D,i})a_i$, which is at least the
\emph{genus-zero cost} $W_k(\mathbf a)=\sum_{i<k}(k-i)a_i$.  Put
\begin{equation}\label{eq:Hk}
H_k(n)=\min_{\mathbf a}W_k(\mathbf a)\in\Z_{\ge0}\cup\{\infty\},
\end{equation}
the minimum being $+\infty$ when there is no allocation.  Then
\begin{equation}\label{eq:lower}
v\bigl(C_{g+k}(n)\bigr)\ge H_k(n)\qquad(k\ge g).
\end{equation}
In particular $Z_n$ is entire: $H_k(n)$ grows at least exponentially in $k$
when finite (Lemma~\ref{lem:sorting} for $p=2$ and Lemma~\ref{lem:primesort}
in general), and $Z_n$ is a polynomial when $n$ is a nonnegative integer.

\subsection{Newton polygons}
For an entire power series $\sum c_du^d$ over a complete discretely valued
field, with $c_0=1$, the horizontal lengths of the edges of the lower convex
hull of the points $(d,v(c_d))$ count the zeros with the corresponding
absolute value, with multiplicity; an edge of horizontal length one
contributes one simple zero, which lies in the coefficient field because the
residual equation is linear.
For completeness: let $f=\sum c_du^d$, with $c_0=1$, be entire over the
complete discretely valued field $L$, and let $\rho<\rho'$ be rationals with denominators prime
to $p$, neither a slope of the Newton polygon.  Over a finite tamely
ramified Galois extension $L'$ of $L$ in which $\rho$ and $\rho'$ are
valuations (adjoin $\varpi^{1/e}$ and the $e$-th roots of unity, for a
uniformizer $\varpi$ of $L$ and an integer $e$ prime to $p$), Weierstrass
preparation in the Tate algebra of the disc $\{v(u)\ge-\rho\}$ writes
$f=P_\rho\cdot g_\rho$ with $P_\rho$ a polynomial with constant term $1$
whose Newton polygon is the part of that of $f$ of slope $<\rho$ and
$g_\rho$ a unit on the disc; by uniqueness $P_\rho$ is fixed by
$\mathrm{Gal}(L'/L)$, so $P_\rho\in L[u]$.  Then $P_{\rho'}/P_\rho\in L[u]$
has the segments of slopes in $(\rho,\rho')$, and the polynomial Newton
polygon theorem gives the count of zeros.  If the only segment there has
horizontal length one, $P_{\rho'}/P_\rho$ is linear over $L$, so its zero
lies in $L$.
We apply this over $\Kh$.  We say that $Z_n$ satisfies the \emph{eventual
Riemann hypothesis} if all edges of its Newton polygon after some degree have
horizontal length one; then all but finitely many zeros are simple, have
pairwise distinct absolute values and lie in $\Kh$.

\begin{lemma}[late vertices]\label{lem:vertices}
Let $(v_d)_{d\ge0}$ be the ordinates of an entire series with $v_d\ge0$ for
all $d$.  Suppose that for some $d_0$ and every $d\ge d_0$ with $v_{d+1}<\infty$
one has $v_{d+1}-2v_d+v_{d-1}>0$ and $v_{d+1}-v_d>v_d/2$, all these ordinates
being finite.  Then every point $(d,v_d)$ with $d\ge d_0$ and $v_d<\infty$ is a
vertex of the Newton polygon, and all edges beyond degree $d_0$ have horizontal
length one.
\end{lemma}

\begin{proof}
The late points form a strictly convex sequence, so the smallest slope from
$(d,v_d)$ to a later point is $v_{d+1}-v_d$.  A secant from an earlier point
$(j,v_j)$ with $j\le d-2$ has slope at most $v_d/(d-j)\le v_d/2$, since
$v_j\ge0$; the secant from $(d-1,v_{d-1})$ has slope $v_d-v_{d-1}<v_{d+1}-v_d$.
So $(d,v_d)$ is a vertex.  A last point of a polynomial is a vertex.
\end{proof}

\subsection{The subcurvature estimate}
Let $q=2$.  The atoms of $n$ are then its nonzero binary digits, listed in
increasing order as $\lambda_1<\lambda_2<\cdots$ (finitely many if $n\ge0$),
and we put $n_k=\lambda_1+\dots+\lambda_k$.

\begin{definition}\label{def:subcurv}
For $k\ge g$ with $H_k(n)<\infty$ the \emph{excess} is
$e_k(n)=v(C_{g+k}(n))-H_k(n)\in[0,\infty]$.  The marked curve $(X,\infty)$
satisfies the \emph{subcurvature estimate} at $n$ if there is $k_0$ such that
\[
e_k(n)<B_k(n):=\max\bigl(1,\lfloor H_{k-1}(n)/3\rfloor\bigr)
\]
for every $k\ge k_0$ with $H_k(n)<\infty$.
\end{definition}

\begin{proposition}\label{prop:sufficient}
If $(X,\infty)$ over $\F_2$ satisfies the subcurvature estimate at $n$, then
$Z_n$ satisfies the eventual Riemann hypothesis.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:sorting} below, $H_{k+1}-2H_k+H_{k-1}=\lambda_{k+1}$ and
$\lambda_{k+1}>H_{k-1}$.  With $v_{g+k}=H_k+e_k$ and $0\le e_k<H_{k-1}/3$
\textup{(}for $H_{k-1}\ge3$\textup{)} for large $k$, the second difference at
$g+k$ exceeds $\lambda_{k+1}-\tfrac23H_{k-1}>0$, and
$v_{g+k+1}-v_{g+k}\ge H_{k+1}-H_k-H_{k-1}/3=n_{k+1}-H_{k-1}/3$, while
$v_{g+k}/2<(H_k+H_{k-1}/3)/2$.  Since $n_{k+1}=n_k+\lambda_{k+1}$ and
$H_k=H_{k-1}+n_k$, the required inequality follows from
$\lambda_{k+1}>H_{k-1}$ and $n_k\ge0$.  Lemma~\ref{lem:vertices} applies.
\end{proof}

\section{Binary class sums}\label{sec:binary}

In this section $q=2$, $g\ge0$ and $k\ge g$.  Over $\F_2$ every required bin
must receive at least one atom, and all coefficients $\kappa_{\mathbf a}$ in
\eqref{eq:allocation} equal $1$.

\begin{lemma}[sorting]\label{lem:sorting}
If $n$ has at least $k$ atoms, the minimum $H_k(n)$ is attained by exactly one
allocation, the one that puts $\lambda_{i+1}$ alone in bin $i$ for $i<k$, and
\begin{equation}\label{eq:Hbinary}
H_k(n)=\sum_{j=1}^k(k-j+1)\lambda_j,\qquad H_k-H_{k-1}=n_k,\qquad
H_{k+1}-2H_k+H_{k-1}=\lambda_{k+1}.
\end{equation}
Every other allocation $\mathbf a$ whose required bins do not consist of
exactly the atoms $\lambda_1,\dots,\lambda_k$ satisfies
$W_k(\mathbf a)\ge H_k+\lambda_{k+1}-\lambda_k$.  Moreover
$H_{k-1}<4\lambda_{k-1}\le\lambda_{k+1}$ and $H_{k-1}<2\lambda_k$.
\end{lemma}

\begin{proof}
In an allocation $\mathbf a$ choose in each required bin $i$ its largest atom
$r_i$; these are $k$ distinct atoms and $a_i\ge r_i$, with equality only if
bin $i$ has one atom.  Let $r_{(1)}<\dots<r_{(k)}$ be the $r_i$ in increasing
order, so $r_{(j)}\ge\lambda_j$.  The costs $k-i$ of the bins are distinct, so
by the rearrangement inequality
\[
W_k(\mathbf a)\ge\sum_ic_ir_i\ge\sum_{j=1}^k(k-j+1)r_{(j)}\ge
\sum_{j=1}^k(k-j+1)\lambda_j ,
\]
where $c_i=k-i$; equality throughout forces one atom per bin, $r_{(j)}=
\lambda_j$, and the antisorted pairing.  If the required atoms are not
exactly $\lambda_1,\dots,\lambda_k$, some required bin contains an atom
$\lambda_j$ with $j>k$, so $r_{(k)}\ge\lambda_{k+1}$ and the last term, of
weight one, gains at least $\lambda_{k+1}-\lambda_k$.  The identities in
\eqref{eq:Hbinary} follow from the formula.  Finally $\lambda_j\le
2^{-(k-1-j)}\lambda_{k-1}$ for $j\le k-1$, so $H_{k-1}<\lambda_{k-1}
\sum_{i\ge0}(i+1)2^{-i}=4\lambda_{k-1}$, and $4\lambda_{k-1}\le2\lambda_k\le
\lambda_{k+1}$.
\end{proof}

\subsection{The leading determinant}
Let $n$ have at least $k$ atoms $\lambda_j=2^{e_j}$, and let
$P_j=F_X^{e_j}\Xi$, so that $f(P_j)=f^{\lambda_j}$ for $f\in K$.  Put
\begin{equation}\label{eq:det}
A_{D,k}=\pi^{(g+k)n_k}\gamma_D^{\,n_k}\det\bigl(f_{D,i}(P_j)\bigr)_{1\le j\le
k,\ 0\le i<k}.
\end{equation}
At the finite weight $n_k$ there are exactly $k$ atoms and $k$ required bins,
so every allocation puts one atom in each required bin and none in the
residual bin; in characteristic two the resulting sum over bijections is the
determinant.  Hence
\begin{equation}\label{eq:prefix}
C_{D,g+k}(n_k)=A_{D,k},\qquad C_{g+k}(n_k)=\sum_DA_{D,k}.
\end{equation}
The pole orders $a_{D,i}$ and the atoms $\lambda_j$ are strictly increasing,
so among the terms $\prod_jf_{D,\sigma(j)}^{\lambda_j}$ of the determinant the
one with $\sigma(j)=j-1$ has strictly the least valuation.  Therefore
\begin{equation}\label{eq:vA}
v(A_{D,k})=H_k(n)+\Delta_D(n),\qquad
\Delta_D(n)=\sum_{i<g}\delta_{D,i}\lambda_{i+1}.
\end{equation}

\begin{lemma}[stable class units]\label{lem:stable}
Let $n$ be an infinite binary word and put
$E_{D,k}=\pi^{-H_k(n)}\gamma_D^{-n_k}A_{D,k}\in\Ki$.  For $k\ge g$
\textup{(}with $\lambda_0:=0$\textup{)},
\[
v(E_{D,k+1}-E_{D,k})\ge\lambda_{k+1}-\lambda_k ,
\]
so $E_{D,k}$ converges to some $E_D(n)\in\Ki$ with $v(E_D(n)-E_{D,k})\ge
\lambda_{k+1}-\lambda_k$ and $v(E_D(n))=\Delta_D(n)$.  Moreover
\begin{equation}\label{eq:congruence}
\pi^{-H_k(n)}C_{g+k}(n)\equiv\cT(n):=\sum_D\gamma_D^{\,n}E_D(n)
\pmod{\{v\ge\lambda_{k+1}-\lambda_k\}}\qquad(k\ge g).
\end{equation}
\end{lemma}

\begin{proof}
When $g=k=0$ we have $E_{D,1}=E_{D,0}=1$, and the bound is trivial.
Note that $E_{D,k}=\pi^{(g+k)n_k-H_k}\det(f_{D,i}^{\lambda_j})$ lies in $\Ki$,
and $v(E_{D,k})=\Delta_D$ by \eqref{eq:vA}.

\emph{The coefficient.}  In \eqref{eq:allocation} at the weight $n$, the
allocations whose required bins hold exactly $\lambda_1,\dots,\lambda_k$
contribute $u_{D,k}^{\,n-n_k}A_{D,k}$, and by Lemma~\ref{lem:sorting} every
other allocation contributes valuation at least $H_k+\lambda_{k+1}-\lambda_k$
(pole defects only increase valuations).  Write $u_{D,k}^{\,n-n_k}=
\gamma_D^{\,n-n_k}w$ with $w=(\pi^{g+k}f_{D,k})^{n-n_k}$; since $\pi^{g+k}f_{D,k}$
is a $1$-unit and $n-n_k$ is a sum of atoms $\ge\lambda_{k+1}$, $w\equiv1$
modulo $\pi^{\lambda_{k+1}}$.  Hence
\[
C_{D,g+k}(n)=\gamma_D^{\,n}\pi^{H_k}\bigl(E_{D,k}\,w+O(\lambda_{k+1}-\lambda_k)
\bigr)=\gamma_D^{\,n}\pi^{H_k}\bigl(E_{D,k}+O(\lambda_{k+1}-\lambda_k)\bigr),
\]
where $O(c)$ denotes an element of valuation at least $c$ and $\gamma_D^n$ is
a unit.

\emph{The comparison of $E_{D,k+1}$ with $E_{D,k}$.}  Expand the
$(k+1)\times(k+1)$ determinant of $E_{D,k+1}$ over bijections $\sigma$.  The
terms with $\sigma(k+1)=k$ give $f_{D,k}^{\lambda_{k+1}}$ times the $k\times k$
determinant, and since $H_{k+1}-H_k=n_{k+1}$ and $a_{D,k}=g+k$ their
normalized sum is $E_{D,k}(\pi^{g+k}f_{D,k})^{\lambda_{k+1}}=E_{D,k}(1+
O(\lambda_{k+1}))$.  For a bijection $\sigma$ with $\sigma(k+1)=i<k$, let
$j_0=\sigma^{-1}(k)\le k$ and let $\tau$ be $\sigma$ with the values at $j_0$
and $k+1$ exchanged.  Then
\[
\sum_ja_{D,\tau(j)}\lambda_j-\sum_ja_{D,\sigma(j)}\lambda_j=
(a_{D,k}-a_{D,i})(\lambda_{k+1}-\lambda_{j_0})\ge\lambda_{k+1}-\lambda_k ,
\]
and $\sum_ja_{D,\tau(j)}\lambda_j\le\sum_ja_{D,j-1}\lambda_j$.  So the
normalized term of $\sigma$ has valuation at least
$\Delta_D+\lambda_{k+1}-\lambda_k$.  This gives the stated bound.  The bounds
$\lambda_{k+1}-\lambda_k$ are nondecreasing and tend to infinity, so
$(E_{D,k})$ converges, with the stated rate; since $\Delta_D(n)$ does not
depend on $k\ge g$ and the rate exceeds it for large $k$, $v(E_D)=\Delta_D$.
Combining with the first part gives \eqref{eq:congruence}.
\end{proof}

\begin{corollary}\label{cor:twoways}
Let $n$ be an infinite binary word and $g\ge0$.
If $\cT(n)\ne0$ then $v(C_{g+k}(n))=H_k(n)+v(\cT(n))$ for all large $k$.  If
$\cT(n)=0$ then $v(C_{g+k}(n))-H_k(n)\ge\lambda_{k+1}-\lambda_k$ for all
$k\ge g$, and in particular this excess exceeds $\tfrac12H_{k-1}(n)$, so the
subcurvature estimate fails at every $k\ge g$ with $H_{k-1}(n)\ge3$.
\end{corollary}

\begin{proof}
Immediate from \eqref{eq:congruence}, with $\lambda_{k+1}-\lambda_k\ge
\lambda_k>\tfrac12H_{k-1}$ by Lemma~\ref{lem:sorting}.
\end{proof}

\section{The dual Lang divisor}\label{sec:duallang}

In this section $q=2$ and $g\ge1$.

\subsection{Facts from the theory of Jacobians}
Put $\Th=\{Z\in J:\ \ell((g-1)\infty-Z)>0\}$ and $\Th_D=\Th+D$ for $D\in J$;
$\Th_D$ depends only on the class of $D$ and is defined over $\F_2$ when $D$
is.  We use the following standard facts
\cite[I, Cor.~5.3, Thm.~5.5, Rem.~5.7, Prop.~8.4, Lemma~8.8, Prop.~8.14, Thm.~9.1; III, Thm.~6.6]{Milne-AV2},
\cite[Prop.~5.20, Thm.~7.5, Prop.~7.6, Prop.~7.34]{vdGM}; three clauses of (J1) are
proved after the list, and (J4) is proved below.
\begin{enumerate}[label=(J\arabic*)]
\item $\Th$ is a theta divisor: $\cO(\Th)$ defines a principal polarization
$\lambda:J\to\widehat J$, and $h^0(\cO(\Th))=1$.  For an isogeny $a$ of $J$,
the polarization map of $a^*\cO(\Th)$ is $\widehat a\lambda a$.  Two line
bundles with the same polarization map differ by an element of
$\Pic^0(J)$, and every effective divisor whose polarization map is $\lambda$
is a translate of $\Th$.  A translate $\Th+x$ equals $\Th$ only for $x=0$.
\item $\cO(\Th_D-\Th)$ lies in $\Pic^0(J)$ and corresponds to $\pm\lambda(D)$
under $\lambda$; in particular $\Th_D$ and $\Th_{D'}$ are linearly equivalent
only if $D=D'$.
\item Under $\lambda$, the dual of the Frobenius $F$ of $J/\F_2$ is the
Verschiebung $V$, and $FV=VF=2$.  Hence the dual of the Lang isogeny $M=1-F$
is $\Mv=1-V$, and pullback by $\Mv$ acts on $\Pic^0(J)\cong J$ as $M$.  The
isogeny $M$ is étale, as $dM=1-dF=1$, with kernel $H=J(\F_2)$; $\ker\Mv$ is the Cartier dual
of the constant group $H$, a diagonalizable group scheme of order $h$, which
is étale if $h$ is odd.
\item \emph{Evaluation determinants.}  For $k\ge g$ and a divisor $D$ of
degree $0$, the determinant $\det(f_{D,i}(P_j))_{j,i}$ of a basis of
$L(D+(g+k-1)\infty)$, viewed as a section of $\boxtimes_j\cO(D+(g+k-1)\infty)$
on $X^k$, has zero divisor $\sigma_k^*\Th_D+\mathfrak D_k$, where
$\sigma_k(P_1,\dots,P_k)=\sum_j\iota(P_j)$ and
$\mathfrak D_k=\sum_{1\le i<j\le k}\Delta_{ij}$ is the sum of the big
diagonals $\Delta_{ij}=\{P_i=P_j\}$; in particular $\mathfrak D_k$ does not
depend on $D$.  This is proved below, after the list.
\end{enumerate}

We regard $\Th$ as a reduced divisor.  By its definition, $Z\in\Th$ exactly
when $Z=(g-1)\infty-\mathcal F$ for an effective divisor $\mathcal F$ of degree $g-1$, so
$\Th=-W_{g-1}$ with $W_r=\sigma_r(X^r)$ ($W_0=\{0\}$), and $\Th_a=\Th+a$ is the
divisor written $\Th^-_a$ in \cite[III, \S6, before Theorem~6.6]{Milne-AV2}
for the base point $P=\infty$.  We use four facts about Jacobians, all
from \cite{Milne-AV2}, over an algebraically closed field.
\begin{enumerate}[label=(F\arabic*)]
\item \cite[III, \S5, first paragraph]{Milne-AV2}: the fibre of
$X^{(r)}\to J$, $\mathcal F\mapsto\mathcal F-r\infty$, through an effective divisor $\mathcal F$ is the
linear system $|\mathcal F|$.
\item \cite[III, Theorem~5.1(a)]{Milne-AV2}: $X^{(g)}\to J$ is birational onto
$J$.  A proper morphism with dense image is surjective, and $X^g\to X^{(g)}$ is
surjective, so $\sigma_g$ is surjective; hence so is $\sigma_r$ for every
$r\ge g$, as $\sigma_r(P_1,\dots,P_g,\infty,\dots,\infty)=
\sigma_g(P_1,\dots,P_g)$.
\item \cite[III, Lemma~6.7]{Milne-AV2}: there is a dense open $U\subset J$
such that for $a\in U$ the linear system $|a+g\infty|$ consists of a single
divisor $D(a)$, which is a sum of $g$ distinct points, and
$\iota^*\Th_a=D(a)$ as Cartier divisors on $X$.
\item Riemann--Roch: $\ell(M)=\deg M+1-g$ when $\deg M\ge 2g-1$; and if
$\ell(M)\ge1$, then $\ell(M-Q)=\ell(M)-1$ for every point $Q$ that is not
one of the finitely many base points of $|M|$.
\end{enumerate}
In (F3), the restriction of a divisor of degree $g$ to $\iota(X)$ having
degree $g$ is Poincaré's formula $\iota(X)\cdot\Th=g$ in a form that also
gives the multiplicities.

The last three clauses of (J1) follow from the others.  First,
$h^0(\cO(\Th))=1$: let $f$ be a rational function on $J$ with
$\divv f+\Th\ge0$.  For $a$ in a dense open subset of $J$ the map
$\psi_a:X\to J$, $Q\mapsto\iota(Q)-a$, satisfies $\psi_a^*\Th=D(a)$, an
effective divisor of degree $g$ with $\ell(D(a))=1$
\cite[III, Lemma~6.7]{Milne-AV2}, so $f\circ\psi_a\in L(D(a))$ is
constant.  Hence $f$ is invariant under translation by every
$\iota(Q)-\iota(Q')$; these points generate $J$, so $f$ is constant.  Next,
if $E$ is effective with polarization map $\lambda$, then
$\cO(E)\cong\cO(\Th)\otimes\mathcal P$ with $\mathcal P\in\Pic^0(J)$, and
$\mathcal P\cong t_x^*\cO(\Th)\otimes\cO(\Th)^{-1}$ for some $x$ because
$\lambda$ is onto; so $\cO(E)\cong\cO(\Th-x)$, and $E=\Th-x$ because this
bundle has a unique section up to scalars.  Finally, if $\Th+x=\Th$ then
$\lambda(-x)=0$, so $x=0$.

\phantomsection\label{prop:evaldet}
\emph{(J4) in the form proved.}  Let $\kappa\supseteq\F_2$ be a perfect
field, let $D$ be a divisor of degree $0$ on $X_\kappa$, let $k\ge g$, and put
$E=D+(g+k-1)\infty$ and $L=\cO_X(E)$.  Let $\delta_D$ be the determinant
$\det(f_i(P_j))_{1\le j\le k,\,0\le i<k}$ of a basis $f_0,\dots,f_{k-1}$ of
$L(E)$, viewed as a section of $L^{\boxtimes k}=\bigotimes_j\mathrm{pr}_j^*L$
on $X^k$.  Then $\delta_D\ne0$ and
\begin{equation*}
\divv(\delta_D)=\sigma_k^*\Th_D+\sum_{1\le i<j\le k}\Delta_{ij}.
\end{equation*}

\begin{proof}[Proof of (J4)]
\emph{Conventions.}  Let $1_E$ be the rational section of $L$ with divisor
$E$; for $f\in L(E)$ the section $f1_E$ is regular with divisor
$\divv(f)+E$, and $\delta_D=\det(f_i\circ\mathrm{pr}_j)\cdot
\bigotimes_j\mathrm{pr}_j^*1_E$, so that $\divv(\delta_D)=
\divv\bigl(\det(f_i\circ\mathrm{pr}_j)\bigr)+\sum_j\mathrm{pr}_j^*E$.  A change
of basis multiplies $\delta_D$ by a nonzero constant, so $\divv(\delta_D)$
does not depend on the basis.  The pullback $\sigma_k^*\Th_D$ is defined
because $\sigma_k$ is surjective (F2).  All three divisors in the claim are
compatible with the base change $X^k_{\bar\kappa}\to X^k_\kappa$ (the divisor
$\Th_D$ stays reduced because $\kappa$ is perfect), and a divisor on
$X^k_\kappa$ vanishes if its pullback to $X^k_{\bar\kappa}$ does.  So we may
and do assume that $\kappa$ is algebraically closed.  By (F4),
$\ell(E)=k$.

\emph{Step 0: $\delta_D\ne0$, and restriction to horizontal curves.}  Choose
$P_1,\dots,P_k$ one at a time, each distinct from the earlier ones and not a
base point of $|E-P_1-\dots-P_{j}|$; by (F4) $\ell(E-\sum_jP_j)=0$, so the
evaluation map $L(E)\to\bigoplus_jL(P_j)$ is injective between spaces of
dimension $k$, and $\delta_D(P_1,\dots,P_k)\ne0$.

Now let $k\ge2$, let $Q=(P_2,\dots,P_k)\in X^{k-1}$ have distinct
coordinates, and suppose $\ell(E-P_2-\dots-P_k)=1$.  Put
$C_Q=X\times\{Q\}\subset X^k$.  The restriction of $L^{\boxtimes k}$ to $C_Q$
is $L$ tensored with the line $\bigotimes_{j\ge2}L(P_j)$, and expanding the
determinant along its first row gives $\delta_D|_{C_Q}=s_Q\otimes e_Q$ with
$e_Q\ne0$ and $s_Q=\sum_ic_i\,f_i1_E\in H^0(X,L)$, where the $c_i$ are the
signed $(k-1)$-minors of the evaluation map $L(E)\to\bigoplus_{j\ge2}
L(P_j)$.  The kernel of that map is $L(E-P_2-\dots-P_k)$, of dimension one,
so the map has rank $k-1$, some $c_i$ is nonzero, and $s_Q\ne0$.  The
section $s_Q$ vanishes at each $P_j$, $j\ge2$ (two equal rows), so it spans
$H^0(L(-P_2-\dots-P_k))$.  Since the divisor of a section restricts to the
divisor of the restricted section on a curve not contained in its support,
\begin{equation*}\tag{R}\label{eq:restrict}
C_Q\not\subset\mathrm{Supp}\,\divv(\delta_D),\qquad
\divv(\delta_D)|_{C_Q}=P_2+\dots+P_k+\mathcal F_Q ,
\end{equation*}
where $\mathcal F_Q$ is the unique effective divisor in $|E-P_2-\dots-P_k|$.

\emph{Step 1: the case $k\ge g+1$.}  Then $k\ge2$.  Put
$G=\divv(\delta_D)$, $T=\sigma_k^*\Th_D$, $\Delta=\sum_{i<j}\Delta_{ij}$ and
$\Gamma=G-T-\Delta$; we show $\Gamma=0$.

(i) \emph{Symmetry.}  A permutation $\tau$ of the factors of $X^k$ satisfies
$\tau^*\delta_D=\pm\delta_D$ under the canonical identification
$\tau^*L^{\boxtimes k}=L^{\boxtimes k}$, and $\sigma_k\circ\tau=\sigma_k$; so
$\tau^*G=G$, $\tau^*T=T$, $\tau^*\Delta=\Delta$ and $\tau^*\Gamma=\Gamma$.

(ii) \emph{Good horizontal curves.}  Let $\mathcal V$ be the set of
$Q=(P_2,\dots,P_k)$ with distinct coordinates and $D-\sigma_{k-1}(Q)\in U$,
with $U$ as in (F3).  As $k-1\ge g$, $\sigma_{k-1}$ is surjective (F2), so $\mathcal V$
is a nonempty open subset of $X^{k-1}$.  For $Q\in\mathcal V$ put
$c=\sigma_{k-1}(Q)$ and $a=D-c\in U$.  The class of $E-P_2-\dots-P_k=
D+g\infty-\sum_{j\ge2}(P_j-\infty)$ is $a+g\infty$, so by (F3) and (F1)
$\ell(E-P_2-\dots-P_k)=1$ and $\mathcal F_Q=D(a)$.  By \eqref{eq:restrict},
$G|_{C_Q}=\sum_{j\ge2}P_j+D(a)$.  On $C_Q$ the map $\sigma_k$ is
$t_c\circ\iota$, so $T|_{C_Q}=\iota^*t_c^*\Th_D=\iota^*(\Th_D-c)=
\iota^*\Th_a=D(a)$ by (F3); in particular $C_Q\not\subset\mathrm{Supp}\,T$.
For $2\le i<j$ the diagonal $\Delta_{ij}$ does not meet $C_Q$.  If $t$ is a
local parameter of $X$ at $P_j$, then $t\circ\mathrm{pr}_1-t\circ
\mathrm{pr}_j$ has nonzero differential at $(P_j,Q)$ and vanishes on the
smooth prime divisor $\Delta_{1j}$, so it is a local equation of
$\Delta_{1j}$ there; its restriction $t-t(P_j)$ to $C_Q$ has a simple zero
at $P_j$, so $\Delta_{1j}|_{C_Q}=P_j$.  Hence $\Delta|_{C_Q}=
\sum_{j\ge2}P_j$, and
\begin{equation*}\tag{$\Gamma$}\label{eq:Gammarestrict}
\Gamma|_{C_Q}=0\qquad(Q\in\mathcal V).
\end{equation*}

(iii) \emph{Every coefficient of $\Gamma$ is zero.}  Let $Y$ be a prime
divisor of $X^k$ that is a component of $G$, $T$ or $\Delta$.  For some
index $i$, the projection $\mathrm{pr}_{\hat\imath}:X^k\to X^{k-1}$
forgetting the $i$-th coordinate maps $Y$ onto a dense subset.  Otherwise,
for every $i$ the closed irreducible set $Y_i=\mathrm{pr}_{\hat\imath}(Y)$ has
dimension at most $k-2$, and $Y\subseteq\mathrm{pr}_{\hat\imath}^{-1}(Y_i)$,
which is irreducible of dimension at most $k-1$; so
$Y=\mathrm{pr}_{\hat\imath}^{-1}(Y_i)$ is stable under changing its $i$-th
coordinate arbitrarily, for every $i$, and then $Y=X^k$, which is absurd.  By
(i) we may replace $Y$ by its image under the transposition $(1\,i)$, and so
assume $i=1$.  Then $Y\cap\mathrm{pr}_{\hat1}^{-1}(\mathcal V)$ is a nonempty open
subset of $Y$; choose $y$ in it lying on no other component of $G$, $T$ or
$\Delta$, and put $Q=\mathrm{pr}_{\hat1}(y)\in\mathcal V$ and $x=\mathrm{pr}_1(y)$.
Near $y$ we have $\Gamma=m\,Y$, with $m$ the coefficient of $\Gamma$ along $Y$.
If $\phi$ is a local equation of $Y$ at $y$, then $\phi|_{C_Q}$ vanishes at
$x$ and is not identically zero, because $C_Q$ lies in none of the supports.
So the coefficient of $x$ in $\Gamma|_{C_Q}$ is $m\cdot\ord_x(\phi|_{C_Q})$
with $1\le\ord_x(\phi|_{C_Q})<\infty$, and \eqref{eq:Gammarestrict} gives
$m=0$.  Hence $\Gamma=0$, which is the claim for $k\ge g+1$.

\emph{Step 2: the case $k=g$.}  Let $D'$ be a divisor of degree $0$.  Choose
a point $R\notin\mathrm{Supp}(D')\cup\{\infty\}$ and put $D=D'+R-\infty$,
so that $D=D'+\iota(R)$ in $J$.  With $E'=D'+(2g-1)\infty$ and
$E=D+2g\infty=E'+R$, choose a basis $f_0,\dots,f_{g-1}$ of $L(E')\subset
L(E)$ and complete it by $f_g\in L(E)\smallsetminus L(E')$.  As
$R\notin\mathrm{Supp}\,E'$, we have $\ord_R(f_g)=-1$ and $\ord_R(f_i)\ge0$ for
$i<g$; so in the fibre $\cO(E)(R)$ the vectors $(f_i1_E)(R)$ vanish for
$i<g$, and $(f_g1_E)(R)\ne0$.  Let $S=X^g\times\{R\}\subset X^{g+1}$.
Expanding $\delta^{(g+1)}_D$ along its last row, and writing
$f_i1_E=(f_i1_{E'})\otimes1_R$ under $\cO(E)=\cO(E')\otimes\cO(R)$,
\[
\delta^{(g+1)}_D\big|_S=\pm(f_g1_E)(R)\otimes\delta^{(g)}_{D'}\otimes
\textstyle\bigotimes_{j\le g}\mathrm{pr}_j^*1_R ,
\]
where $\delta^{(g)}_{D'}$ is built from $f_0,\dots,f_{g-1}$; it is nonzero by
Step~0.  Hence $S\not\subset\mathrm{Supp}\,\divv(\delta^{(g+1)}_D)$ and
\begin{equation*}\tag{S}\label{eq:slice}
\divv(\delta^{(g+1)}_D)\big|_S=\divv(\delta^{(g)}_{D'})+
\sum_{j\le g}\mathrm{pr}_j^*R .
\end{equation*}
By Step~1 at level $g+1$, $\divv(\delta^{(g+1)}_D)=\sigma_{g+1}^*\Th_D+
\sum_{i<j\le g+1}\Delta_{ij}$.  On $S$ we have $\sigma_{g+1}=
t_{\iota(R)}\circ\sigma_g$, so $(\sigma_{g+1}^*\Th_D)|_S=
\sigma_g^*(\Th_D-\iota(R))=\sigma_g^*\Th_{D'}$, which is defined since
$\sigma_g$ is surjective (F2).  Also $\Delta_{ij}|_S=\Delta_{ij}$ for
$i<j\le g$, and $\Delta_{j,g+1}|_S=\mathrm{pr}_j^*R$, by the local equation
used in Step~1.  Comparing with \eqref{eq:slice} gives
$\divv(\delta^{(g)}_{D'})=\sigma_g^*\Th_{D'}+\sum_{i<j\le g}\Delta_{ij}$.
\end{proof}

In the notation of Section~\ref{sec:setting}, $f_{D,0},\dots,f_{D,k-1}$ is a
basis of $L(D+(g+k-1)\infty)$ because $a_{D,k-1}\le g+k-1<a_{D,k}$ for
$k\ge g$, and the identity used in the proof of Lemma~\ref{lem:thetaratio},
$\divv(\delta_D)=\sigma_k^*\Th_D+\mathfrak D_k-\sum_j\mathrm{pr}_j^*
(D+(g+k-1)\infty)$ with $\delta_D$ read as a rational function, follows from
(J4) and the conventions at the start of its proof.  The construction in
Lemma~\ref{lem:offtheta} over $\F_{2^f}$ is covered by taking
$\kappa=\F_{2^f}$.

\subsection{The theta ratios}
Fix a reference class $B\in H$.  By (J2), $h(\Th_D-\Th_B)$ is principal for
$D\in H$; by Hilbert 90, and since $\F_2^\times=1$, there is a unique
$R_D\in\F_2(J)$ with
\[
\divv(R_D)=h(\Th_D-\Th_B).
\]

\begin{lemma}\label{lem:thetaratio}
For $k\ge g$ and every binary word with at least $k$ atoms,
$Z_k:=\sum_{j\le k}\iota(P_j)\notin\Th_B\cup\Th_D$ and
\[
\Bigl(\frac{A_{D,k}}{A_{B,k}}\Bigr)^h=R_D(Z_k).
\]
\end{lemma}

\begin{proof}
On $X^k$ consider the rational function
$\Psi=(\delta_D/\delta_B)^h\prod_j(\alpha_D/\alpha_B)(P_j)$, where
$\delta_D=\det(f_{D,i}(P_j))$.  By (J4), $\divv(\delta_D)=\sigma_k^*\Th_D+
\mathfrak D_k-\sum_j\mathrm{pr}_j^*(D+(g+k-1)\infty)$, so
\[
\divv(\Psi)=h\,\sigma_k^*(\Th_D-\Th_B)-h\sum_j\mathrm{pr}_j^*(D-B)+
\sum_j\mathrm{pr}_j^*(hD-hB)=\divv(\sigma_k^*R_D).
\]
So $\Psi/\sigma_k^*R_D$ is a nonzero constant on the geometrically connected
projective variety $X^k$, defined over $\F_2$, hence equal to $1$.  At the
point $(P_1,\dots,P_k)$, whose coordinates are distinct, $\delta_D$ and
$\delta_B$ are nonzero by \eqref{eq:vA}, so $Z_k\notin\Th_D\cup\Th_B$, and
$\prod_j\alpha_D(P_j)=\alpha_D^{n_k}=\gamma_D^{hn_k}$.  Evaluating $\Psi$ there
gives the claim.
\end{proof}

\subsection{Trivializing the class roots}
By (J3), $(\Mv)^*(\Th_D-\Th_B)$ is linearly equivalent to zero for $D\in H$,
because $M(D-B)=0$.  By Hilbert 90, and as $\F_2^\times=1$, there is a unique
$r_D\in\F_2(J)$ with
\begin{equation}\label{eq:rD}
\divv(r_D)=(\Mv)^*(\Th_D-\Th_B),\qquad r_B=1,\qquad r_D^h=R_D\circ\Mv .
\end{equation}

\begin{lemma}\label{lem:independent}
The functions $r_D$, $D\in H$, are linearly independent over $\overline\F_2$.
\end{lemma}

\begin{proof}
Let $G=\ker\Mv$.  For a point $\gamma$ of $G$ with values in any
$\F_2$-algebra, translation by $\gamma$ preserves the divisor of $r_D$, so
$r_D(z+\gamma)/r_D(z)$ is an invertible function on $J\times G$, hence a
unit of $\cO(G)$; the cocycle identity makes it a character $\chi_D$ of $G$.
If $\chi_D=\chi_{D'}$ then $r_D/r_{D'}$ is $G$-invariant and equals
$\rho\circ\Mv$ for a rational function $\rho$ with $\divv(\rho)=\Th_D-
\Th_{D'}$, so $D=D'$ by (J2).  Distinct characters of the diagonalizable
group $G$ are linearly independent in $\cO(G)\otimes\overline{\F_2(J)}$.  If
$\sum_Dc_Dr_D=0$ with $c_D\in\overline\F_2$, translating by the universal
point of $G$ gives $\sum_D c_Dr_D\otimes\chi_D=0$, hence $c_Dr_D=0$ for all
$D$.
\end{proof}

\begin{theorem}[dual Lang divisor]\label{thm:duallang}
Put $\cS=\divv\bigl(\sum_{D\in H}r_D\bigr)+(\Mv)^*\Th_B$.  Then $\cS$ is a
nonzero effective divisor on $J$ defined over $\F_2$, independent of the
choice of $B$, and there is an effective divisor $\Th_*$ on $J$, defined over
$\F_2$ and a translate of $\Th$, such that
\[
\cS=M^*\Th_* .
\]
If the set $\{\Th_D: D\in H\}$ is stable under $[-1]$, then $\Th_*$ is
symmetric.  In particular, if $h$ is odd and $\{\Th_D\}$ is the set of
$H$-translates of a symmetric $\F_2$-rational theta divisor $\Th_0$, then
$\Th_*=\Th_0$.
\end{theorem}

\begin{proof}
Since $\divv(r_D)+(\Mv)^*\Th_B=(\Mv)^*\Th_D\ge0$, the sum $\sum_Dr_D$ is a
section of $\cO((\Mv)^*\Th_B)$, nonzero by Lemma~\ref{lem:independent}; so
$\cS$ is effective and nonzero.  Replacing $B$ by $B'$ replaces each $r_D$ by
$r_D/r_{B'}$, and $\cS$ is unchanged.

\emph{Invariance under $H$.}  For $U\in H$ we have $FU=U$, hence $VU=VFU=2U$
and $\Mv U=-U$, so $\Mv\circ t_U=t_{-U}\circ\Mv$ for the translation $t_U$.
Therefore $\divv(t_U^*r_D)=(\Mv)^*t_{-U}^*(\Th_D-\Th_B)=(\Mv)^*(\Th_{D+U}-
\Th_{B+U})$, and as both sides are $\F_2$-rational,
$t_U^*r_D=r_{D+U}/r_{B+U}$.  Summing over $D$,
$t_U^*\sum_Dr_D=\bigl(\sum_Dr_D\bigr)/r_{B+U}$, and
$t_U^*(\Mv)^*\Th_B=(\Mv)^*\Th_{B+U}$, so $t_U^*\cS=\cS$.  Since $M$ is an
étale quotient map with group $H$, the $H$-invariant effective divisor $\cS$
descends: $\cS=M^*\Th_*$ with $\Th_*$ effective and defined over $\F_2$.

\emph{$\Th_*$ is a translate of $\Th$.}  By (J1) and (J3), the polarization
map of $\cO(\cS)=\cO((\Mv)^*\Th_B)$ is $M\lambda\Mv$, and that of
$M^*\cO(\Th_*)$ is $\Mv\lambda_{\Th_*}M$.  Identifying $\widehat J$ with $J$
by $\lambda$, we get $\Mv\lambda_{\Th_*}M=M\Mv=\Mv M$, and cancelling the
isogenies $\Mv$ and $M$ in $\End(J)\otimes\Q$ gives $\lambda_{\Th_*}=\lambda$.
By (J1), $\Th_*$ is a translate of $\Th$.

\emph{Symmetry.}  If $[-1]$ permutes the $\Th_D$, the computation above with
$[-1]$ in place of $t_U$ gives $[-1]^*\cS=\cS$; as $M$ commutes with $[-1]$
and $M^*$ is injective on divisors, $[-1]^*\Th_*=\Th_*$.  If moreover
$\Th_*=\Th_0+x$ with $\Th_0$ symmetric, then $\Th_0-x=\Th_0+x$, so $2x=0$ by
(J1); $x$ is $\F_2$-rational because $\Th_*$ and $\Th_0$ are, so $x\in
H[2]=0$ when $h$ is odd.
\end{proof}

\subsection{Formal points of a binary word}\label{subsec:formal}
For a binary word $n=\sum_{a\ge0}b_a2^a$ put
\[
Z(n)=\sum_{a\ge0}b_aF^a\iota(\Xi)\in\widehat J,
\]
a convergent sum in the formal group, since $F^a\iota(\Xi)$ has coordinates of
valuation at least $2^a$.  For a finite word this is $Z_k$ of
Lemma~\ref{lem:thetaratio}.  For a formal point $T$ write $\ord(T)$ for the
least valuation of its coordinates in a system of formal parameters at the
origin; this does not depend on the system.  Then $\ord(T\pm T')\ge
\min(\ord T,\ord T')$ with equality if $\ord T\ne\ord T'$, $\ord(FT)=2\ord(T)$,
and a homomorphism of formal groups does not decrease $\ord$; a formal
automorphism preserves it.

\begin{lemma}[unique expansions]\label{lem:unique}
Let $R$ be a formal point with $0<\ord(R)<\infty$.  If two binary words
$(b_a)$, $(b'_a)$ give the same point $\sum b_aF^aR=\sum b'_aF^aR$, they are
equal.  If they first differ at position $a_0$, then
$\ord(\sum b_aF^aR-\sum b'_aF^aR)=2^{a_0}\ord(R)$.
\end{lemma}

\begin{proof}
The difference is $\pm F^{a_0}R$ plus a point of order at least
$2^{a_0+1}\ord(R)$.
\end{proof}

Let $\Mv$ act on formal points.  Every formal point $Z$ has a unique preimage
$Q=(\Mv)^{-1}Z$ in $\widehat J$ over the perfect closure of $\Ki$: a preimage
exists over an algebraic closure, any preimage reduces to a geometric point
of $\ker\Mv$, subtracting it gives a preimage reducing to $0$, and two such
differ by a point of $\ker\Mv$ reducing to $0$, which is $0$ because the
connected part of $\ker\Mv$ is infinitesimal.  The preimage is fixed by the
separable Galois group, so it is purely inseparable over $\Ki$.
Let $G^0$ be the connected part of $\ker\Mv$, of order $P_h=2^m$; then $F^m$
factors through $J\to J/G^0$, the image of $Q$ in $J/G^0$ is the unique
preimage of $Z$ under the étale map $J/G^0\to J$ reducing to $0$, hence
$\Ki$-rational and a power series in $Z$; so $F^mQ$ is a power series in $Z$,
whence $Q\in J(\Kh)$ and $Z\mapsto Q$ is continuous.  When $h$ is odd, $\Mv$ is
étale and $(\Mv)^{-1}$ is a formal automorphism.  Put
\[
Q(n)=(\Mv)^{-1}Z(n),\qquad W(n)=MQ(n),\qquad \Mv W(n)=MZ(n).
\]

\begin{lemma}\label{lem:offtheta}
For an infinite binary word $n$ and every $D\in J(\overline\F_2)$,
$Z(n)\notin\Th_D$.
\end{lemma}

\begin{proof}
Let $D,D'\in J(\F_{2^f})$.  The construction of Lemma~\ref{lem:thetaratio}
over $\F_{2^f}$, with an integer $N$ killing $D-D'$ in place of $h$, gives
$(\delta_D/\delta_{D'})^N\prod_j\beta(P_j)=R_{D,D'}(Z_k)$ with
$\divv R_{D,D'}=N(\Th_D-\Th_{D'})$ and $\beta$ a normalized function with
$\divv\beta=N(D-D')$; the valuation of the left side is fixed for $k\ge g$,
because $v(f(P_j))=\lambda_jv(f)$ and the leading terms of the determinants
are unique, as in \eqref{eq:vA}.  Near the origin $R_{D,D'}=\epsilon\,\vt_D^N/\vt_{D'}^N$ with
local equations $\vt_D$ of $\Th_D$ and a unit $\epsilon$, whose values at
$Z_k$ have valuation $0$.  So $v(\vt_D(Z_k))-v(\vt_{D'}(Z_k))$ is bounded
independently of $k$.  If $Z(n)\in\Th_D$, then $v(\vt_D(Z_k))\to\infty$ by
continuity, hence $v(\vt_{D'}(Z_k))\to\infty$ and $Z(n)\in\Th_{D'}$ for every
$D'\in J(\overline\F_2)$.  But $J(\overline\F_2)$ is Zariski dense in $J$, so
$Z(n)-J(\overline\F_2)\subset\Th$ is impossible.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:dichotomy}, alternatives (1) and (2)}
Near the origin let $\ell_B$ be a local equation of $(\Mv)^*\Th_B$, and put
$\psi_D=r_D\ell_B$ and $\psi=\sum_D\psi_D$; these are regular, and $\psi$ is a
local equation of $\cS=M^*\Th_*$.  For a finite prefix $n_k$, both
$\psi_D(Q(n_k))/\psi_B(Q(n_k))=r_D(Q(n_k))$ and $A_{D,k}/A_{B,k}$ lie in $\Kh$
and have equal $h$-th powers by Lemma~\ref{lem:thetaratio} and
\eqref{eq:rD}; the only root of unity in $\Kh=\F_2((\pi^{1/P_h}))$ is $1$, so
\begin{equation}\label{eq:ratio}
\frac{\psi_D(Q(n_k))}{\psi_B(Q(n_k))}=\frac{A_{D,k}}{A_{B,k}},\qquad
\frac{\psi(Q(n_k))}{\psi_B(Q(n_k))}=\frac{\sum_DA_{D,k}}{A_{B,k}} .
\end{equation}
Now let $n$ be infinite and let $k\to\infty$.  The right side equals
$\sum_D\gamma_D^{n_k}E_{D,k}/(\gamma_B^{n_k}E_{B,k})$, which tends to
$\cT(n)/(\gamma_B^nE_B(n))$ by Lemma~\ref{lem:stable}.  On the left,
$Q(n_k)\to Q(n)$, and $\psi_B(Q(n))\ne0$ by Lemma~\ref{lem:offtheta}.  Hence
\begin{equation}\label{eq:Tpsi}
\cT(n)=\gamma_B^{\,n}E_B(n)\,\frac{\psi(Q(n))}{\psi_B(Q(n))},
\end{equation}
so $\cT(n)=0$ if and only if $Q(n)\in M^*\Th_*$, that is, $W(n)\in\Th_*$.
Corollary~\ref{cor:twoways} now gives the two alternatives, with
$E_X(n)=v(\cT(n))$; in the first, the excess is eventually constant while
$H_{k-1}(n)\to\infty$, so the subcurvature estimate holds, and
Proposition~\ref{prop:sufficient} gives the eventual Riemann hypothesis.  The
periodicity clause of (2) is proved in Section~\ref{sec:periodic}.  \qed

\begin{remark}
In the first alternative, $E_X(n)=\Delta_B(n)+v(\psi(Q(n)))-v(\psi_B(Q(n)))$,
independently of the local frame.
\end{remark}

\section{Algebraic formal sums}\label{sec:periodic}

\begin{lemma}\label{lem:christol}
Let $A_0/\F_2$ be an abelian variety, let $R\in A_0(K)$ be a point which, as a
point of $A_0(\Ki)$, is a formal point at the origin with
$0<\ord(R)<\infty$, and let $S=\sum_{i\ge0}b_iF^iR$ with $b_i\in\{0,1\}$.  If
$S$ is algebraic over $K$, the word $(b_i)$ is eventually periodic.
\end{lemma}

Here $S$ is algebraic over $K$ when its coordinates in an affine chart at
the origin are; this does not depend on the chart.  For a finite extension
$K'$ of $K$ inside $\Ki$, let $X'$ be the smooth projective curve over $\F_2$
with function field $K'$.  The only elements of $\Ki=\F_2((\pi))$ algebraic
over $\F_2$ are $0$ and $1$ (a nonzero one is $1+w$ with $v(w)>0$ and
$(1+w)^m=1$ for an odd $m$, which forces $w=0$), so $X'$ is geometrically
integral.  By \cite[I, Theorem~3.2]{Milne-AV2}, a point $T\in A_0(K')$ is the
generic point of a unique morphism $\phi_T:X'\to A_0$, and
$\phi_{T_1+T_2}=\phi_{T_1}+\phi_{T_2}$, since both sides agree at the generic
point.

\begin{lemma}[heights]\label{lem:heights}
Let $L$ be a symmetric ample line bundle on $A_0$ over $\F_2$, and for
$T\in A_0(K')$ put $h_0(T)=\deg_{X'}\phi_T^*L$.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $h_0(T)\ge0$, $h_0(-T)=h_0(T)$, $h_0(0)=0$, and
$h_0(T_1+T_2)\le\bigl(\sqrt{h_0(T_1)}+\sqrt{h_0(T_2)}\bigr)^2$;
\item $h_0(FT)=2h_0(T)$;
\item for every $c$ the set $\{T\in A_0(K'):h_0(T)\le c\}$ is finite;
\item if $L$ is very ample, $x_0,\dots,x_n$ are the coordinates of the
embedding $A_0\subset\mathbb P^n$ it defines, $x_0(0)\ne0$, and $T$ is a formal
point at the place of $K'$ below $\Ki$, then each $y_l(T)=(x_l/x_0)(T)\in K'$
has a pole divisor of degree at most $h_0(T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\phi_0$ is constant, $h_0(0)=0$; and $h_0(-T)=\deg\phi_T^*[-1]^*L=h_0(T)$.
Apply the theorem of the cube in the form \cite[I, Corollary~5.3]{Milne-AV2}
to $\phi_{T_1},\phi_{T_2},\phi_{T_3}:X'\to A_0$ and take degrees:
$\beta(T_1,T_2)=h_0(T_1+T_2)-h_0(T_1)-h_0(T_2)$ satisfies
$\beta(T_1+T_2,T_3)=\beta(T_1,T_3)+\beta(T_2,T_3)$, so $\beta$ is symmetric and
biadditive.  From $\beta(T,-T)=h_0(0)-2h_0(T)$ and $\beta(T,-T)=-\beta(T,T)$ we get
$h_0=\tfrac12\beta(\cdot,\cdot)$.  Some power $L^{\otimes m}$ is very ample; for the
embedding it defines, some coordinate hyperplane does not contain
$\phi_T(X')$ (the coordinate hyperplanes have empty intersection), and it
pulls back to an effective divisor, so $mh_0(T)=\deg\phi_T^*L^{\otimes m}\ge0$.  Hence $(a,b)\mapsto h_0(aT_1+bT_2)=a^2h_0(T_1)+ab\,\beta(T_1,T_2)+
b^2h_0(T_2)$ is nonnegative on $\Z^2$, so on $\Q^2$ by homogeneity and on
$\mathbb R^2$ by continuity; so $\beta(T_1,T_2)^2\le4h_0(T_1)h_0(T_2)$, which is
the inequality.

(b) As $A_0$ is defined over $\F_2$, $F$ is the absolute Frobenius $F_{A_0}$
of the $\F_2$-scheme $A_0$, and $\phi_{FT}=F_{A_0}\circ\phi_T$ (both send the
generic point to the point with squared coordinates).  Raising transition
functions to the square shows $F_{A_0}^*L\cong L^{\otimes2}$ (see also
\cite[proof of Prop.~7.34]{vdGM}), so
$h_0(FT)=\deg\phi_T^*L^{\otimes2}=2h_0(T)$.

(c) Replace $L$ by a very ample power $L^{\otimes m}$, which multiplies $h_0$ by
$m$, and embed $A_0\subset\mathbb P^n$ over $\F_2$.  A morphism
$X'\to\mathbb P^n$ is determined by the line bundle $M=\phi^*\cO(1)$ and the
sections $\phi^*x_0,\dots,\phi^*x_n\in H^0(X',M)$, up to isomorphism of $M$.
Each $H^0(X',M)$ is a finite set.  For each $e$ there are finitely many $M$
of degree $e$: a closed point $P'$ of $X'$ gives an injection
$M\mapsto M(tP')$ into degree $e+t\deg P'$, and for $e+t\deg P'\ge g(X')$
every such bundle is $\cO(F')$ with $F'$ effective, of which there are
finitely many because $X'$ has finitely many closed points of each degree.
As $T\mapsto\phi_T$ is injective, (c) follows.

(d) $y_l(T)=\phi_T^*x_l/\phi_T^*x_0$ with $\phi_T^*x_0\ne0$, since $\phi_T$
maps the place below $\Ki$ to $0$; its pole divisor is at most
$\divv(\phi_T^*x_0)$, of degree $\deg\phi_T^*\cO(1)=h_0(T)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:christol}]
Fix an affine open $W\ni0$ of $A_0$ over $\F_2$ with coordinates
$y_1,\dots,y_n$.  Formal points over $\Ki$ lie in $W$, and
$y_l(FT)=y_l(T)^2$.  Let $K'=K(y_1(S),\dots,y_n(S))\subset\Ki$, a finite
extension of $K$.  Then $S$, $R$, $B_N=\sum_{i<N}b_iF^iR$ and $S-B_N$ lie in
$A_0(K')$.  Put $S_N=\sum_{i\ge0}b_{N+i}F^iR\in A_0(\Ki)$, so that
$F^NS_N=S-B_N$.

\emph{Step 1: $S_N\in A_0(K')$ for every $N$.}  We first show: if $z\in\Ki$
and $z^2\in K'$, then $z\in K'$.  Squaring is an isomorphism $K'\to K'^2$
carrying $\F_2(\pi)$ onto $\F_2(\pi^2)$, so $[K'^2:\F_2(\pi^2)]=
[K':\F_2(\pi)]$, while $[K':\F_2(\pi^2)]=2[K':\F_2(\pi)]$; hence
$[K':K'^2]=2$.  As $v(\pi)=1$ is odd, $\pi\notin K'^2$, so $K'=K'^2+\pi K'^2$.
Write $z^2=a^2+\pi b^2$ with $a,b\in K'$.  Then $(z+a)^2=\pi b^2$ in $\Ki$, and
$b\ne0$ would make $\pi$ a square in $\Ki$; so $b=0$ and $z=a\in K'$.  Now
$y_l(S_N)^{2^N}=y_l(F^NS_N)=y_l(S-B_N)\in K'$, and $N$ applications of the
claim give $y_l(S_N)\in K'$.

\emph{Step 2: the heights of the tails are bounded.}  With $h_0$ as in
Lemma~\ref{lem:heights} on $A_0(K')$, parts (a) and (b) give
$\sqrt{h_0(B_N)}\le\sum_{i<N}\sqrt{h_0(F^iR)}=\sqrt{h_0(R)}\sum_{i<N}2^{i/2}<
(\sqrt2+1)\,2^{N/2}\sqrt{h_0(R)}$, and
\[
2^Nh_0(S_N)=h_0(F^NS_N)=h_0(S-B_N)\le\bigl(\sqrt{h_0(S)}+\sqrt{h_0(B_N)}\bigr)^2 .
\]
Hence $h_0(S_N)\le\bigl(\sqrt{h_0(S)}+(\sqrt2+1)\sqrt{h_0(R)}\bigr)^2$ for every
$N\ge0$.

\emph{Step 3.}  By Lemma~\ref{lem:heights}(c) the points $S_N$ form a finite
set, so $S_N=S_{N'}$ for some $N<N'$.  Lemma~\ref{lem:unique}, whose proof
applies verbatim to the formal group of any abelian variety over $\F_2$,
applied to $R$ and the words $(b_{N+i})_{i\ge0}$ and $(b_{N'+i})_{i\ge0}$,
shows that these words are equal.  So $b_{i+N'-N}=b_i$ for all $i\ge N$.
\end{proof}

The proof uses $R\in A_0(K)$ only through $R\in A_0(K')$; it works verbatim
when $R$ is merely algebraic over $K$, with $K'=K(y(S),y(R))$.  Some such
hypothesis is needed: for $R$ only in $A_0(\Ki)$ the lemma is false.  Take any
word $(b_i)$ with $b_0=1$ that is not eventually periodic, and any
$S'\in A_0(K)$ that is a formal point with $0<\ord(S')<\infty$ (for instance
$\iota(\Xi)$ on $J$).  The operator $\Phi=\sum_ib_iF^i=1+F\Psi$, with
$\Psi=\sum_{i\ge1}b_iF^{i-1}$, is an automorphism of the group of formal
points, with inverse $\sum_{j\ge0}(-F\Psi)^j$, which converges because
$\ord((F\Psi)^jT)\ge2^j\ord(T)$; and $\ord(\Phi T)=\ord(T)$.  So
$R=\Phi^{-1}S'$ is a formal point with $0<\ord(R)<\infty$, and
$\sum_ib_iF^iR=S'$ is algebraic over $K$.  The proof above uses neither
Christol's theorem nor the representation \eqref{eq:fraction} of the first
version of this paper; Remark~\ref{rem:fraction} writes that route out.

\begin{remark}[the representation \eqref{eq:fraction}]\label{rem:fraction}
The first version of this paper wrote the coordinates of $S-B_N$ in the form
\begin{equation}\label{eq:fraction}
\frac{\sum_jP_{j,N}(\pi)u_j}{\sum_jQ_{j,N}(\pi)u_j},
\qquad u_j\in\F_2[[\pi]]\ \text{algebraic over }\F_2(\pi),\quad
\deg P_{j,N},\deg Q_{j,N}\le C2^N,
\end{equation}
with one finite list $(u_j)$ and one constant $C$ for all $N$, and then
concluded with Christol's theorem \cite{Christol},
\cite[Th\'eor\`eme~1, p.~406, and \S6, p.~407]{CKMR}.  Here is the
bookkeeping behind \eqref{eq:fraction}; it needs only $R\in A_0(K)$.  Let
$L$ be symmetric and very ample, $A_0\subset\mathbb P^n$, $W=\{x_0\ne0\}$
with $x_0(0)\ne0$, and $y_l=x_l/x_0$.

(i) \emph{Addition law.}  The function $y_l\circ m$ on $A_0\times A_0$ is
regular at $(0,0)$, and the local ring of $W\times W$ there is a localization
of its coordinate ring; so $y_l\circ m=P_l(y,y')/Q_l(y,y')$ on a Zariski
neighbourhood $\Omega$ of $(0,0)$, with $P_l,Q_l\in\F_2[Y_1,\dots,Y_n,
Y'_1,\dots,Y'_n]$ of total degree at most $\delta$ and $Q_l(y(0),y(0))\ne0$.
If $T,T'$ are formal points over $\Ki$, then $(T,T')$ extends to a morphism
$\mathrm{Spec}\,\cO_\infty\to A_0\times A_0$ sending the closed point to
$(0,0)$, so $(T,T')\in\Omega(\Ki)$; moreover $Q_l(y(T),y(T'))\equiv
Q_l(y(0),y(0))\not\equiv0$ modulo $\pi$, and
$y_l(T+T')=P_l(y(T),y(T'))/Q_l(y(T),y(T'))$.

(ii) \emph{Heights.}  By Lemma~\ref{lem:heights} with $K'=K$ and Step~2
above, $h_0(-B_N)=h_0(B_N)\le c_R2^N$ with $c_R=(\sqrt2+1)^2h_0(R)$, so by
Lemma~\ref{lem:heights}(d) each $y_l(-B_N)\in K$ has a pole divisor of degree
at most $c_R2^N$.

(iii) \emph{Trace-dual coordinates.}  Since $\pi\notin K^2$, $\pi$ is a
separating element of $K$ \textup{(}otherwise the separable closure $K_s$ of
$\F_2(\pi)$ in $K$ would satisfy $K\supseteq K_s^{1/2}=K_s(\pi^{1/2})$, by the
degree count of Step~1, and $\pi$ would be a square in $K$\textup{)}.  Let
$d=[K:\F_2(\pi)]$, fix a basis $\omega_1,\dots,\omega_d$ of $K/\F_2(\pi)$ and
let $\omega_m^*$ be the dual basis for the trace form, so that
$f=\sum_m\mathrm{Tr}(f\omega_m^*)\,\omega_m$ for $f\in K$.  Let $M_0$ bound the
degrees of the pole divisors of the $\omega_m^*$.  If $g\in K$ has pole order
at most $a_Q$ at each point $Q$ above a point $t$ of $\mathbb P^1$ with
uniformizer $s_t$, then $s_t^ag$ with $a=\max_Q\lceil a_Q/e_Q\rceil$ is
integral over $\cO_t$, so $\mathrm{Tr}(g)$ has pole order at most
$a\le\sum_{Q\mid t}a_Q$ at $t$; summing with residue degrees, the pole divisor
of $\mathrm{Tr}(g)$ on $\mathbb P^1$ has degree at most that of $g$.  Hence,
if $f$ has a pole divisor of degree at most $M$, each coordinate
$\mathrm{Tr}(f\omega_m^*)$ is a ratio of polynomials in $\pi$ of degree at
most $M+M_0$.

(iv) \emph{Assembly.}  By (ii) and (iii), with $M'=c_R2^N+M_0$ and $\beta_N$
the product of the $nd$ denominators,
$y_l(-B_N)=\beta_N(\pi)^{-1}\sum_m\alpha_{l,m,N}(\pi)\,\omega_m$ with
$\beta_N,\alpha_{l,m,N}\in\F_2[\pi]$ of degree at most $2ndM'$.  Apply (i)
with $T=S$, $T'=-B_N$, and multiply numerator and denominator by
$\beta_N^\delta$.  Expanding, each becomes $\sum_jP'_{j,N}(\pi)w_j$, where
$w_j$ runs over the monomials of total degree at most $\delta$ in
$y_1(S),\dots,y_n(S),\omega_1,\dots,\omega_d$, and $\deg P'_{j,N}\le
2\delta ndM'\le C2^N$ with $C$ independent of $N$.  Each $w_j$ lies in
$\Ki$ and is algebraic over $\F_2(\pi)$.  With $e_0\ge\max_j(-v(w_j))$ and
$u_j=\pi^{e_0}w_j\in\F_2[[\pi]]$, multiplying numerator and denominator by
$\pi^{e_0}$ gives \eqref{eq:fraction}.  The denominator is nonzero, as it is
$\pi^{e_0}\beta_N^\delta$ times the unit $Q_l(y(S),y(-B_N))$.

(v) \emph{Conclusion along this route.}  The coordinates $y_l(S_N)$ lie in
$\F_2[[\pi]]$, and $y_l(S_N)^{2^N}$ is the fraction \eqref{eq:fraction}.  For
$0\le a<2^N$ let $\Lambda_{a,N}(\sum c_i\pi^i)=\sum_rc_{2^Nr+a}\pi^r$; then
$\Lambda_{a,N}(f^{2^N}g)=f\Lambda_{a,N}(g)$ for $f,g\in\F_2[[\pi]]$.  Choosing
$a$ with $\Lambda_{a,N}$ of the denominator nonzero gives
$y_l(S_N)=\Lambda_{a,N}(\text{num})/\Lambda_{a,N}(\text{den})$.  Writing a
polynomial of degree at most $C2^N$ as $\sum_{c<2^N}\pi^cP_c(\pi^{2^N})$ with
$\deg P_c\le C$, and using $\Lambda_{a,N}(\pi^cu)=\Lambda_{a-c,N}(u)$ for
$c\le a$ and $\pi\Lambda_{2^N+a-c,N}(u)$ for $c>a$, numerator and denominator
lie in the $\F_2$-span of the series $\pi^e\Lambda_{b,N}(u_j)$ with
$0\le e\le C+1$.  Christol's theorem, in the form that the $2$-kernel
$\{\Lambda_{b,N}(u):N\ge0,\ 0\le b<2^N\}$ of a power series $u$ algebraic over
$\F_2(\pi)$ is finite \cite[Th\'eor\`eme~1 and \S6]{CKMR}, puts this span in one finite
$\F_2$-vector space for all $N$.  So the $S_N$ take finitely many values, and
Step~3 concludes.
\end{remark}

\begin{proof}[Proof of the periodicity clause of Theorem~\ref{thm:dichotomy}]
Let $P=\iota(\Xi)$, $Z=Z(n)$ and $B_N=\sum_{i<N}b_iF^iP\in J(K)$, and suppose
$Z$ lies in a proper closed subvariety of $J_K$; let $Y$ be its Zariski
closure over $K$.  The point $Z-B_N$ has coordinates in $\Ki^{2^N}$.  The
elements $1,\pi,\dots,\pi^{2^N-1}$ form a basis of $K$ over $K^{2^N}$ and are
linearly independent over $\Ki^{2^N}$, as their valuations are distinct
modulo $2^N$; decomposing a polynomial relation satisfied by $Z-B_N$ in this
basis shows that $Y-B_N$ is defined over $K^{2^N}$.  The Hilbert points of
the subschemes $Y-B_N$ converge in $\Ki$ to the Hilbert point of $Y-Z$, by
continuity of the translation action on the Hilbert scheme; those with
$N\ge m$ have coordinates in the closed subfield $\Ki^{2^m}$.  So the Hilbert
point of $Y-Z$ has coordinates in $\bigcap_m\Ki^{2^m}=\F_2$, and
$Y_{\Ki}=Z+(Y_0)_{\Ki}$ for a closed subscheme $Y_0$ of $J$ defined over
$\F_2$.  The condition that a point translates $Y_0$ to $Y$ is algebraic and
has a solution, so it has a solution $Q_0$ over $\overline K$, and $Z-Q_0$
stabilizes $Y_0$.  The stabilizer $\{x: x+Y_0=Y_0\}=\bigcap_{y\in Y_0}(Y_0-y)$
is closed in $J$; with its reduced structure over $\overline\F_2$ it is a
closed subgroup variety, which is smooth (a reduced group scheme over a
perfect field), so its identity component $B_0$ is a connected smooth
proper group, an abelian subvariety, of finite index.  It is stable under
$\mathrm{Gal}(\overline\F_2/\F_2)$ because $Y_0$ is, so $B_0$ is defined over
$\F_2$.
Let $\beta:J\to A_0=J/B_0$; it is nonzero because $Y_0$ is proper and
nonempty.
Then $\beta(Z)=\beta(Q_0)+\beta(Z-Q_0)$ is algebraic over $K$, since $Q_0$ is
and $\beta(Z-Q_0)$ lies in the finite group $\beta(\mathrm{Stab}(Y_0))$, whose
points are defined over $\overline\F_2$; and $R=\beta(P)$ lies in $A_0(K)$,
since $P=\iota(\Xi)\in J(K)$ and $\beta$ is defined over $\F_2$; it is a
formal point of finite positive order, because $\beta(P)\ne0$: otherwise
$\beta\circ\iota=0$ at the generic point, hence on $X$, and then $\beta=0$
since the Abel image generates $J$.
Lemma~\ref{lem:christol} applied to $R=\beta(P)$ shows that the word of $n$ is
eventually periodic.

In alternative (2), $W(n)\in\Th_*$ means $Z(n)\in\Mv(M^{-1}\Th_*)$, a proper
closed subvariety defined over $\F_2$, since $M$ and $\Mv$ are finite.
\end{proof}

\section{The resonant curve}\label{sec:resonant}

In Sections~\ref{sec:resonant}--\ref{sec:count},
\[
X:\ y^2+y=x^5+x+1\quad\text{over }\F_2,\qquad \infty=O,
\]
the point above $x=\infty$, and $\iota=\iota_O$, $P=\iota(\Xi)$.

\begin{lemma}\label{lem:curvedata}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X$ is smooth of genus $2$, $O$ is its only point above $x=\infty$ and
is a rational Weierstrass point, $\#X(\F_2)=1$, $\#X(\F_4)=9$, the
numerator of the zeta function of $X$ is
$1-2u+4u^2-4u^3+4u^4=(1-2u+2u^2)(1+2u^2)$, so $h=3$, and $J$ is
supersingular.
\item $x$ and $y$ have pole orders $2$ and $5$ at $O$, $\pi=x^2/y$ is a
uniformizer, the Weierstrass semigroup at $O$ is generated by $2$ and $5$,
$dx$ has divisor $2O$, the differentials $dx,\ x\,dx$ form a basis of
$H^0(X,\Omega^1)$, and the Cartier operator satisfies $\mathcal C(dx)=0$ and
$\mathcal C(x\,dx)=dx$.
\item $s(x,y)=(x+1,\ y+x^2+x)$ is an involution of $X$ fixing $O$.
\item $\Th=\iota(X)$, it is symmetric, and $\Th_*=\iota(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The partial derivative in $y$ is $1$, so the affine curve is smooth; the
pole of $x^5+x+1$ at $x=\infty$ has odd order $5$, so $O$ is totally
ramified, rational, and the genus is $(5-1)/2=2$.  At $x\in\F_2$ the right
side is $1$, while $y^2+y=0$ on $\F_2$, so $X(\F_2)=\{O\}$.  Over $\F_4$,
$x^5=x^2$ and $x^5+x+1=x^2+x+1\in\F_2$ for all four $x$, giving two points
each, so $\#X(\F_4)=9$.  The numerator follows from these counts, $h$ is its
value at $u=1$, and every reciprocal root $\alpha$ satisfies $\alpha^8=16$, so
$J$ is supersingular.  (b) The pole orders follow from $y^2+y=x^5+\cdots$, so
$v(\pi)=5-4=1$.  Differentiating the equation gives $dy=(x^4+1)\,dx$; the
regular differentials of $y^2+y=f(x)$ with $\deg f=5$ are $dx$ and $x\,dx$,
and $dx$ has divisor $(2g-2)O=2O$.  Since $K=K^2(x)$, a differential
$(g_0^2+g_1^2x)\,dx$ has Cartier image $g_1dx$.  (c) Substituting,
$(y+x^2+x)^2+(y+x^2+x)=x^5+x^4+1=(x+1)^5+(x+1)+1$, and $s^2=1$.  (d) Since $O$
is a Weierstrass point, $Q+\bar Q\sim2O$ for the hyperelliptic conjugate
$\bar Q$, so $\Th=\{O-Q\}=\{\iota(\bar Q)\}=\iota(X)$, and $-\iota(Q)=
\iota(\bar Q)$.  The classes $\Th_D=\Th+D$, $D\in H$, are the $H$-translates of
$\Th$, a set stable under $[-1]$, and $h=3$ is odd, so
Theorem~\ref{thm:duallang} gives $\Th_*=\iota(X)$.
\end{proof}

\subsection{An endomorphism identity}

\begin{lemma}\label{lem:endo}
In $\End(J)$ one has $s=F+V-1$.  With $t=F+V$, this gives $t^2=2t$ and
\begin{equation}\label{eq:sL}
s\,\Mv=1-F+F^2 .
\end{equation}
\end{lemma}

\begin{proof}
Let $P_0=(T,Y)$ be the generic point, with $Y^2+Y=T^5+T+1$, and consider
\[
\phi=y+(T^2+1)x^2+(T^4+1)x+Y+(T^2+1)T^2+(T^4+1)T .
\]
Its pole divisor is $5O$.  It vanishes at $P_0$ to order at least two, since
$dy/dx=x^4+1$ equals $T^4+1$ there.
Write $\phi=\phi_1+c$ with $\phi_1=y+(T^2+1)x^2+(T^4+1)x$ and
$c=Y+(T^2+1)T^2+(T^4+1)T=Y+T^5+T^4+T^2+T$.  Using $Y^2=Y+T^5+T+1$ and
$Y^4=Y+T^{10}+T^5+T^2+T$, the values of $\phi_1$ at $F_X^2P_0=(T^4,Y^4)$, at
$\overline{F_XP_0}=(T^2,Y^2+1)$ and at
$\overline{sF_XP_0}=(T^2+1,Y^2+T^4+T^2+1)$ are
\begin{align*}
&(Y+T^{10}+T^5+T^2+T)+(T^{10}+T^8)+(T^8+T^4),\\
&(Y+T^5+T)+(T^6+T^4)+(T^6+T^2),\\
&(Y+T^5+T^4+T^2+T)+(T^2+1)^3+(T^2+1)^3,
\end{align*}
using $T^4+1=(T^2+1)^2$ in the third; each equals $c$, so $\phi$ vanishes at
these three points.  Together with $P_0$ they have the distinct
$x$-coordinates $T$, $T^4$, $T^2$, $T^2+1$, so these are its five zeros, and
in $J$
\[
2P+F^2P-FP-sFP=0 ,
\]
using $\iota(\bar Q)=-\iota(Q)$ and that $F$ and $s$ commute with $\iota$.  An
endomorphism killing the Abel image of the generic point is zero, because
that image generates $J$; so $F^2-F-sF+2=0$.  Writing $2=VF$ and cancelling
the isogeny $F$ on the right gives $s=F+V-1$.  Then $s^2=1$ gives $t^2=2t$,
and $s(1-V)-(1-F+F^2)=2t-4-(F^2+V^2)=2t-t^2=0$, since $F^2+V^2=t^2-4$.
\end{proof}

\begin{remark}\label{rem:pointcounts}
The identity can also be read off from point counts: $s$ and $F$ commute, the
fixed points of $Fs$ on $X$ give $\mathrm{tr}(Fs)=2$, and $\mathrm{tr}(F)=2$;
with the characteristic polynomial of Lemma~\ref{lem:curvedata}(a) and
$s\ne1$, $t$ acts by $2$ and $0$ on the $(\pm1)$-parts of $s$.
\end{remark}

\begin{proof}[Proof of the remark]
\emph{Conventions.}  For $\alpha\in\End(J)$ let $P_\alpha\in\Z[T]$ be the
monic polynomial of degree $4$ with $P_\alpha(r)=\deg(\alpha-r)$ for all
$r\in\Z$ \cite[I, Thm.~10.9]{Milne-AV2}.  For every prime $\ell\neq2$ it is
the characteristic polynomial of $\alpha$ on the Tate module $T_\ell J$
\cite[I, Prop.~10.20]{Milne-AV2}, and $\mathrm{tr}(\alpha)$, its trace
there, is minus the coefficient of $T^3$ in $P_\alpha$.  Degrees, hence
$P_\alpha$, do not change under extension of the base field.  As in the proof
of Lemma~\ref{lem:endo}, $s$ also denotes the automorphism of $J$ with
$s\circ\iota=\iota\circ s$; it exists and is unique by the universal property
of $\iota$ \cite[III, Prop.~6.1]{Milne-AV2}, because $s(O)=O$
(Lemma~\ref{lem:curvedata}(c)).  Let $F_X$ be the $2$-power Frobenius morphism
of $X$, $(a,b)\mapsto(a^2,b^2)$ on points.

\emph{Step 1: $s$ and $F$ commute, and $s\neq1$ in $\End(J)$.}  A regular map
$\varphi$ defined over $\F_2$ satisfies $\varphi\circ F=F\circ\varphi$ for the
Frobenius morphisms of source and target \cite[II, \S1, before
Thm.~1.1]{Milne-AV2}.  Hence $\iota\circ F_X=F\circ\iota$, as $O$ is rational,
and $F_X\circ s=s\circ F_X$; directly, both send $(a,b)$ to
$(a^2+1,\ b^2+a^4+a^2)$.  So
$Fs\iota=F\iota s=\iota F_Xs=\iota sF_X=s\iota F_X=sF\iota$, and the
uniqueness in \cite[III, Prop.~6.1]{Milne-AV2} gives $Fs=sF$.  If $s$ were the
identity of $J$, then $\iota(sQ)=\iota(Q)$ for every $Q\in X(\overline{\F}_2)$.
As $g\ge1$, two points of $X$ are linearly equivalent only if they are equal,
since otherwise a function with a single simple pole would make $X$ rational.
So $sQ=Q$ for every $Q$, which is false: $s$ adds $1$ to the $x$-coordinate
of every affine point.

\emph{Step 2: $\mathrm{tr}(F)=2$, and $P_F=(T^2-2T+2)(T^2+2)$.}  Let
$a_1,\dots,a_4$ be the roots of $P_F$.  The Frobenius of $J$ over $\F_4$ is
$F^2$, with characteristic polynomial roots $a_i^2$.  By
\cite[III, Thm.~11.1]{Milne-AV2} over $\F_2$ and over $\F_4$, and
Lemma~\ref{lem:curvedata}(a),
\[
1=\#X(\F_2)=3-\textstyle\sum_ia_i,\qquad 9=\#X(\F_4)=5-\sum_ia_i^2 ,
\]
so $\mathrm{tr}(F)=\sum_ia_i=2$ and $\sum_ia_i^2=-4$.  For every complex
embedding, $|a_i|=\sqrt2$ \cite[II, Thm.~1.1(b)]{Milne-AV2}, so
$\bar a_i=2/a_i$; and $\sum_i\bar a_i=\overline{\sum_ia_i}=2$.  Also
$\prod_ia_i=P_F(0)=\deg F\ge0$, and $(\prod_ia_i)^2=\prod_ia_i\bar a_i=16$
because $P_F$ is real,
so $\prod_ia_i=4$.  Hence
\[
\textstyle\sum_{i<j<k}a_ia_ja_k=4\sum_ia_i^{-1}=2\sum_i\bar a_i=4,\qquad
\sum_{i<j}a_ia_j=\tfrac12\bigl((\sum_ia_i)^2-\sum_ia_i^2\bigr)=4 ,
\]
and $P_F=T^4-2T^3+4T^2-4T+4=(T^2-2T+2)(T^2+2)$.  This is the reverse of the
numerator in Lemma~\ref{lem:curvedata}(a).

\emph{Step 3: $\mathrm{tr}(Fs)=2$.}  First, the fixed points of $F_Xs$ on
$X(\overline{\F}_2)$ are found.  $O$ is one.  An affine point $(a,b)$ is fixed
exactly when $a^2+1=a$ and $b^2+a^4+a^2=b$.  The first condition gives
$a\in\F_4\setminus\F_2$, so $a^4=a$ and $a^2+a=1$, and the second becomes
$b^2+b=1$.  But the equation of $X$ gives $b^2+b=a^5+a+1=a^2+a+1=0$.  So
$O$ is the only fixed point.

To turn this count into a trace, let
\[
X':\ v^2+v=u^5+u^4+u^2+u+1\quad\text{over }\F_2 .
\]
As in Lemma~\ref{lem:curvedata}(a), $X'$ is smooth of genus $2$, with one
rational point $O'$ above $u=\infty$.  For $u\in\F_2$ the right side is $1$,
and $v^2+v=1$ has no root in $\F_2$; so $\#X'(\F_2)=1$.  Let $\omega\in\F_4$
satisfy $\omega^2+\omega+1=0$, and put
\[
\psi(u,v)=(x,y)=\bigl(u+\omega,\ v+\omega(u^2+u+1)\bigr).
\]
Then $x^2+x=u^2+u+1$ and $x^5+x+1=u^5+\omega u^4+\omega^2u$, so
\[
y^2+y+x^5+x+1=(v^2+v)+u^5+u^4+u^2+u+1 ,
\]
because $\omega^2(u^4+u^2+1)+\omega(u^2+u+1)+u^5+\omega u^4+\omega^2u=
u^5+u^4+u^2+u+1$ when $\omega^2+\omega=1$.  So $\psi$ maps $X'$ to $X$.  It
is an isomorphism of the affine curves over $\F_4$, with inverse
$(x,y)\mapsto(x+\omega,\ y+\omega(x^2+x))$.  Hence it extends to an
isomorphism $\psi:X'_{\F_4}\to X_{\F_4}$ of the smooth completions, with
$\psi(O')=O$.  For $(u,v)\in X'(\overline{\F}_2)$,
\begin{align*}
\psi(F_{X'}(u,v))&=\bigl(u^2+\omega,\ v^2+\omega(u^4+u^2+1)\bigr),\\
s\bigl(F_X(\psi(u,v))\bigr)&=s\bigl(u^2+\omega^2,\ v^2+\omega^2(u^4+u^2+1)\bigr)
=\bigl(u^2+\omega,\ v^2+\omega(u^4+u^2+1)\bigr),
\end{align*}
using $(u^2+\omega^2)^2+(u^2+\omega^2)=u^4+u^2+1$ and $\omega^2+1=\omega$.
Both maps send $O'$ to $O$.  So $\psi\circ F_{X'}=s\circ F_X\circ\psi$, as
morphisms over $\overline{\F}_2$.

Let $J'$ be the Jacobian of $X'$, with Abel map $\iota'$ based at $O'$ and
Frobenius $F'$, and let $\psi_J:J'\to J$ be the isomorphism over
$\overline{\F}_2$ with $\psi_J\iota'=\iota\psi$ \cite[III,
Prop.~6.1]{Milne-AV2}.  Then
\[
\psi_JF'\iota'=\psi_J\iota'F_{X'}=\iota\psi F_{X'}=\iota sF_X\psi
=sF\iota\psi=sF\psi_J\iota' ,
\]
so $\psi_JF'=sF\psi_J$ by uniqueness.  Hence
$\deg(F'-r)=\deg\bigl(\psi_J^{-1}(sF-r)\psi_J\bigr)=\deg(sF-r)$ for all
$r\in\Z$, and $P_{F'}=P_{sF}$.  Now \cite[III, Thm.~11.1]{Milne-AV2} for
$X'$ over $\F_2$ gives $1=\#X'(\F_2)=3-\mathrm{tr}(F')$.  So
$\mathrm{tr}(Fs)=\mathrm{tr}(sF)=2$.

\emph{Step 4: the $(\pm1)$-parts of $s$.}  Fix a prime $\ell\neq2$ and put
$U=T_\ell J\otimes_{\Z_\ell}\overline{\Q}_\ell$, of dimension $4$
\cite[I, Prop.~10.5]{Milne-AV2}.  Let $\mathrm i,\rho\in\overline{\Q}_\ell$
satisfy $\mathrm i^2=-1$ and $\rho^2=-2$.  By Step~2, $F$ has the eigenvalues
$1+\mathrm i$, $1-\mathrm i$, $\rho$ and $-\rho$ on $U$.  They are distinct:
the two quadratic factors have discriminants $-4$ and $-8$, and their
difference $-2T$ vanishes only at $T=0$, which is a root of neither.  So
$U=\bigoplus_aU_a$, with lines $U_a$ on which $F$ acts by $a$.  By Step~1,
$s$ preserves each $U_a$.  As $s^2=1$, it acts on $U_a$ by some
$\varepsilon_a\in\{\pm1\}$.  By (J3), $FV=2$.  As $P_F(0)=4\neq0$, $F$ is
invertible on $U$, so $V=2F^{-1}$ acts on $U_a$ by $2/a$.

By Step~3,
\[
2=\mathrm{tr}(sF)=\sum_a\varepsilon_aa
=(\varepsilon_{1+\mathrm i}+\varepsilon_{1-\mathrm i})
+(\varepsilon_{1+\mathrm i}-\varepsilon_{1-\mathrm i})\,\mathrm i
+(\varepsilon_\rho-\varepsilon_{-\rho})\,\rho .
\]
Now $-2$ is not a square in $\Q(\mathrm i)$: $(c+d\mathrm i)^2=-2$ with
$c,d\in\Q$ forces $cd=0$ and $c^2-d^2=-2$, which is impossible.  So
$[\Q(\mathrm i,\rho):\Q]=4$, and $1,\mathrm i,\rho$ are linearly independent
over $\Q$.  Since the $\varepsilon_a$ are integers, comparing coefficients
gives $\varepsilon_{1+\mathrm i}=\varepsilon_{1-\mathrm i}=1$ and
$\varepsilon_\rho=\varepsilon_{-\rho}=:\varepsilon$.  If $\varepsilon=1$,
then $s=1$ on $U$, hence on $T_\ell J\subset U$, hence in $\End(J)$: the
group $\End(J)$ is free of finite rank and $\End(J)\otimes\Z_\ell\to
\End(T_\ell J)$ is injective \cite[I, Thm.~10.15]{Milne-AV2}, so
$\End(J)\to\End(T_\ell J)$ is injective.
This contradicts Step~1.  So $\varepsilon=-1$.  The $(+1)$-part of $s$ is
$U_{1+\mathrm i}\oplus U_{1-\mathrm i}$, and the $(-1)$-part is
$U_\rho\oplus U_{-\rho}$.  On $U_a$, $t=F+V$ acts by $a+2/a$.  This is
$(1\pm\mathrm i)+(1\mp\mathrm i)=2$ for $a=1\pm\mathrm i$, and
$\pm(\rho-\rho)=0$ for $a=\pm\rho$, since $2/\rho=-\rho$.  So $t$ acts by $2$
on the $(+1)$-part of $s$ and by $0$ on its $(-1)$-part.  The same holds on
$T_\ell J\otimes\Q_\ell$, whose $(\pm1)$-parts are the images of the
projectors $(1\pm s)/2$.

The sign $\varepsilon$ is not seen by $\mathrm{tr}(Fs)$, since the two lines
$U_{\pm\rho}$ contribute $\varepsilon(\rho-\rho)=0$; it is fixed by $s\neq1$.

\emph{Step 5: the identity.}  On each $U_a$, $t$ acts by $1+\varepsilon_a$,
that is, as $1+s$.  So $t=1+s$ on $U$, hence on $T_\ell J$, hence in
$\End(J)$ by \cite[I, Thm.~10.15]{Milne-AV2}.  This is $s=F+V-1$.  Then
$t^2=2t$ and \eqref{eq:sL} follow as in the proof of Lemma~\ref{lem:endo}.
In particular $t(1+s)=(1+s)^2=2(1+s)$ and $t(1-s)=1-s^2=0$: $t$ acts by $2$
and $0$ on the abelian subvarieties $(1+s)J$ and $(1-s)J$.
\end{proof}

\subsection{\texorpdfstring{The resonance at $n=-3$}{The resonance at n = -3}}
The binary word of $-3$ is $1011111\cdots$: its atoms are $\lambda_1=1$ and
$\lambda_j=2^j$ for $j\ge2$.  By Lemma~\ref{lem:sorting},
\begin{equation}\label{eq:H3}
H_k(-3)=2^{k+2}-3k-4 .
\end{equation}

\begin{proposition}\label{prop:counterexample}
Put $Z_+=Z(-3)$.  Then $W(-3)=sP\in\Th_*$, so $\cT(-3)=0$, and for all
$k\ge2$
\[
v\bigl(C_{2+k}(-3)\bigr)-H_k(-3)\ge2^k>\tfrac13H_{k-1}(-3).
\]
In particular the subcurvature estimate fails at $n=-3$ at every index $k\ge2$.
\end{proposition}

\begin{proof}
Since $\sum_{a\ge0}F^aP=M^{-1}P$ in $\widehat J$, we have
$Z_+=M^{-1}P-FP$, so $MZ_+=(1-F+F^2)P=\Mv sP$ by \eqref{eq:sL}, using that $s$
commutes with $V$.  Hence $\Mv(W(-3)-sP)=0$.  As $h=3$ is odd, $\ker\Mv$ is
étale and its only point reducing to the origin is $0$; so $W(-3)=sP=
\iota(s\Xi)\in\iota(X)=\Th_*$.  By \eqref{eq:Tpsi}, $\cT(-3)=0$, and
Corollary~\ref{cor:twoways} gives the excess bound
$\lambda_{k+1}-\lambda_k=2^k$.  Finally
$\tfrac13H_{k-1}(-3)=\tfrac13(2^{k+1}-3k-1)<2^k$.
\end{proof}

\subsection{The replacement ordinate}

\begin{theorem}\label{thm:ordinate}
For $k\ge2$,
\[
v\bigl(C_{2+k}(-3)\bigr)=H_k(-3)+4\cdot2^k-2=H_{k+1}(-3)+1=2^{k+3}-3k-6 .
\]
\end{theorem}

The rest of this section proves Theorem~\ref{thm:ordinate}.

\emph{Classes.}  $H=\{0,B,-B\}$.  Since $\Th(\F_2)=\{0\}$, the classes $\pm B$
are generic: their pole sequences are $2,3,4,\dots$ and $\delta_{\pm B,i}=0$.
The trivial class has pole sequence $0,2,4,5,\dots$, so
$(\delta_{0,0},\delta_{0,1})=(2,1)$ and
\begin{equation}\label{eq:Delta0}
\Delta_0(-1)=4,\qquad\Delta_0(-3)=6 .
\end{equation}
We take $B$ as the reference class.  Since $0\notin\Th_B$, the functions
$r_D$ are regular at the origin, and as $\Mv$ is étale the series
$\varphi_D=r_D\circ(\Mv)^{-1}$ are integral power series over $\F_2$ in formal
coordinates.  Put $\Phi=\sum_D\varphi_D=1+\varphi_0+\varphi_{-B}$.  Near the
origin the zero divisor of $\Phi$ is $\tau^*\Th_*$, with
$\tau=M(\Mv)^{-1}$, and by \eqref{eq:ratio}
\begin{equation}\label{eq:Phi}
\frac{\sum_DA_{D,k}}{A_{B,k}}=\Phi(Z_k),\qquad\text{so}\qquad
\frac{C_{2+k}(n_k)}{A_{B,k}}=\Phi(Z(n_k)) .
\end{equation}
Put $Y_\infty=Z(-1)=M^{-1}P$.  Letting $k\to\infty$ in \eqref{eq:ratio} and
using \eqref{eq:vA} and \eqref{eq:Delta0},
\begin{equation}\label{eq:table}
v(\varphi_0(Y_\infty))=4,\quad v(\varphi_0(Z_+))=6,\quad
v(\varphi_{-B}(Y_\infty))=v(\varphi_{-B}(Z_+))=0 .
\end{equation}

\emph{Invariant derivatives.}  Let $e\in\mathrm{Lie}(J)$ be the image of
$\partial/\partial\pi$ at $O$, so that $P=\pi e+O(\pi^2)$ in formal
coordinates, and let $D_e$ be the invariant derivation of $\widehat J$ in the
direction $e$.  Identify the invariant $1$-forms with $H^0(X,\Omega^1)$ by
$\iota^*$, with basis $\omega_1\leftrightarrow dx$, $\omega_2\leftrightarrow
x\,dx$; then $\omega_1(e)=0$ and $\omega_2(e)=1$, by
Lemma~\ref{lem:curvedata}(b).

\begin{lemma}\label{lem:derivatives}
Let $\vt$ be a local equation of $\Th=\iota(X)$ at the origin.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v\bigl((D_e\vt)(P)\bigr)=v\bigl((D_e\vt)(sP)\bigr)=2$.
\item $D_e^2=0$.
\item $v\bigl((D_e\varphi_0)(Y_\infty)\bigr)=2$ and
$v\bigl((D_e\Phi)(Z_+)\bigr)=2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $d\vt=a\,\omega_1+b\,\omega_2$ near the origin, with regular
functions $a,b$.  Then $D_e\vt=b$.  Restricting to the curve $\Th=\iota(X)$,
on which $\vt=0$, gives $a+bx=0$ as functions on $X$ near $O$.  The curve is
smooth at $0$ with tangent $e$, so $a(0)\ne0$ and $a$ is a unit near the
origin.  Hence $b=a/x$ on the curve, and at $\iota(\Xi)=P$ and at
$\iota(s\Xi)=sP$ the function $b$ has valuation $v(a)-v(x)=0+2$, since $x$ and
$x\circ s=x+1$ have valuation $-2$ at $\Xi$.

(b)
$D_e^2$ is the invariant derivation attached to $e^{[2]}$, where $[2]$ is the
$2$-operation of the $2$-Lie algebra $\mathrm{Lie}(J)$.  Write
$\langle\omega,\xi\rangle=\omega(\xi)$ for the natural pairing of invariant
$1$-forms with $\mathrm{Lie}(J)$.  By \cite[proof of Theorem~4.4,
p.~110]{Oda}, the Dieudonné module of the Frobenius kernel of $J$ is the
space of invariant $1$-forms, on which $F$ acts trivially and $V$ acts as the
Cartier operator $\mathcal C$ \textup{(}see also \cite[Theorem~5.10 and
Corollary~5.11, pp.~126--131]{Oda}\textup{)}, and its dual is $\mathrm{Lie}(J)$,
on which $F$ acts as the $2$-operation (over $\F_2$ the twists
$(k,\sigma)\otimes_k$ of \cite{Oda} are trivial).
Since $F$ on the dual module is the
transpose of $V$, followed by the Frobenius of the coefficients
\cite[Definition~3.5, p.~82]{Oda}, this says
\[
\langle\omega,\xi^{[2]}\rangle=\langle\mathcal C\omega,\xi\rangle^2
\qquad(\omega\ \text{invariant},\ \xi\in\mathrm{Lie}(J)).
\]
By \cite[Theorem~4.4(4), p.~106]{Oda}, the same dual module is
$H^1(X,W_X)/VH^1(X,W_X)$, on which $F$ acts through the Witt vector
Frobenius; as $X$ is a curve, $H^2(X,W_X)=0$ by Grothendieck's vanishing
theorem, and the exact sequence
$0\to W_X\xrightarrow{V}W_X\to\cO_X\to0$ identifies this quotient with
$H^1(X,\cO_X)$, with $F$ acting as the Frobenius.  So under the resulting
isomorphism $\mathrm{Lie}(J)\cong H^1(X,\cO_X)$ the $2$-operation is the
Frobenius of $H^1(X,\cO_X)$; we do not use this form.  The pullback $\iota^*$
commutes with $\mathcal C$, so by Lemma~\ref{lem:curvedata}(b)
$\mathcal C\omega_1=0$ and $\mathcal C\omega_2=\omega_1$.  Hence
$\langle\omega_1,e^{[2]}\rangle=\langle0,e\rangle^2=0$ and
$\langle\omega_2,e^{[2]}\rangle=\omega_1(e)^2=0$.  So $e^{[2]}=0$.

(c) Near the origin $\varphi_0$ is a local equation of
$(\Mv)^{-1*}(\Mv)^*\Th=\Th$, so $\varphi_0=\epsilon\vt$ with a unit
$\epsilon$.  Since $Y_\infty=P+FY_\infty$ and $FY_\infty=\pi^2e+O(\pi^4)$,
Taylor expansion at $P$ along invariant derivations gives, for any integral
series $G$, $G(Y_\infty)=G(P)+\pi^2(D_eG)(P)+O(\pi^4)$.  Applied to
$G=D_e\varphi_0$ and using (b), $(D_e\varphi_0)(Y_\infty)=(D_e\varphi_0)(P)+
O(\pi^4)$, and $(D_e\varphi_0)(P)=\epsilon(P)(D_e\vt)(P)$ since $\vt(P)=0$.
By (a) its valuation is $2$.

For $\Phi$: near the origin $\Phi=\epsilon'\cdot(\vt\circ\tau)$ with a unit
$\epsilon'$.  Since $dF=0$ we have $dM=1$, and $ds=dV-1=-d\Mv=d\Mv$ by
Lemma~\ref{lem:endo}, so $d\tau=(ds)^{-1}=ds$; and $ds(e)=e$, because $s$
fixes $O$ and acts on its one-dimensional tangent space over $\F_2$ by a
nonzero scalar.  Hence $D_e(\vt\circ\tau)=(D_e\vt)\circ\tau$.  As
$\tau(Z_+)=W(-3)=sP\in\Th$, we get $(D_e\Phi)(Z_+)=\epsilon'(Z_+)
(D_e\vt)(sP)$, of valuation $2$ by (a).
\end{proof}

\emph{Reciprocal sums.}  For a class $D$ and $j\ge1$ let
$U_{D,j}=\mathrm{span}_{\F_2}\{f_{D,0},\dots,f_{D,j-1}\}$ and let
\[
e_{D,j}(T)=\frac{\prod_{w\in U_{D,j}}(T+w)}{\prod_{0\ne w\in U_{D,j}}w}
=T+c_{D,j}T^2+\cdots,
\]
an $\F_2$-linear polynomial with root space $U_{D,j}$; put
$u_{D,j}=e_{D,j}(f_{D,j})^{-1}$, $e_{D,0}(T)=T$ and $u_{D,0}=f_{D,0}^{-1}$.
Since $e_{D,j}'=1$, we have $1/e_{D,j}(T)=\sum_{w}1/(T+w)$; expanding
$1/e_{D,j}(T+\varepsilon)=1/(e_{D,j}(T)+e_{D,j}(\varepsilon))$ to second order
in $\varepsilon$, and adjoining $f_{D,j}$ to the root space,
\begin{equation}\label{eq:recip}
\sum_{w\in U_{D,j}}\frac1{(f_{D,j}+w)^3}=u_{D,j}^3+c_{D,j}u_{D,j}^2,\qquad
e_{D,j+1}=e_{D,j}+u_{D,j}e_{D,j}^2,\qquad c_{D,j+1}=c_{D,j}+u_{D,j}.
\end{equation}
For $k\ge2$, the monics of degree $2+k$ in the class of $D$ are
$f_{D,k}+U_{D,k}$ by \eqref{eq:monics}, so by \eqref{eq:unit}
\begin{equation}\label{eq:Cm3}
C_{D,2+k}(-3)=\pi^{-3(2+k)}\gamma_D^{-3}u_{D,k}^2c_{D,k+1} .
\end{equation}
Counting pole orders in the defining products, for $k\ge2$,
\begin{equation}\label{eq:vu}
v(u_{D,k})=2^ka_{D,k}-\sum_{i<k}2^ia_{D,i}=2^{k+1}+\Delta_D(-1),\qquad
v(c_{D,k})=a_{D,0}\quad(k\ge1),
\end{equation}
the second because $c_{D,k}=\sum_{0\ne w\in U_{D,k}}w^{-1}$ and $f_{D,0}$ is
the unique nonzero element of least pole order.  Hence
\begin{equation}\label{eq:vCB}
v\bigl(C_{\pm B,2+k}(-3)\bigr)=H_k(-3),\qquad
v\bigl(C_{0,2+k}(-3)\bigr)=H_k(-3)+6 .
\end{equation}

\emph{Moore determinants.}  Put $Y_j=Y_\infty-F^jY_\infty=Z(2^j-1)$ and
$Z_j^-=Y_{j+1}-FP=Z(2^{j+1}-3)$, the formal points of the prefixes of $-1$
and of $-3$ with $j$ atoms, and $R_{D,j}=\varphi_D(Y_j)$,
$R^-_{D,j}=\varphi_D(Z^-_j)$.

\begin{lemma}\label{lem:moore}
For $j\ge2$ write $\hat u_{D,j}=\gamma_D^{-1}u_{D,j}$ and
$\hat c_{D,j}=\gamma_D^{-1}c_{D,j}$.  Then
\[
\frac{\hat u_{D,j}}{\hat u_{B,j}}=\frac{R_{D,j}^2}{R_{D,j+1}},\qquad
\frac{\hat c_{D,j}}{\hat c_{B,j}}=\frac{R^-_{D,j}}{R_{D,j}^2},\qquad
\frac{C_{D,2+k}(-3)}{C_{B,2+k}(-3)}=R^-_{D,k+1}
\Bigl(\frac{R_{D,k}}{R_{D,k+1}}\Bigr)^4\ (k\ge2).
\]
\end{lemma}

\begin{proof}
Let $\cM_{D,j}=\det(f_{D,i}^{2^r})_{0\le r,i<j}$ be the Moore determinant and
$\cN_{D,j}$ the determinant with row exponents $1,4,8,\dots,2^j$.  The Moore
determinant of $f_{D,0},\dots,f_{D,j-1},T$ is an additive polynomial in $T$
with root space $U_{D,j}$, leading coefficient $\cM_{D,j}$, linear
coefficient $\cM_{D,j}^2$ and quadratic coefficient $\cN_{D,j}$.  Hence
$e_{D,j}(T)=\cM_{D,j}(f,T)/\cM_{D,j}^2$, $u_{D,j}=\cM_{D,j}^2/\cM_{D,j+1}$
and $c_{D,j}=\cN_{D,j}/\cM_{D,j}^2$.  Now $\cM_{D,j}$ and $\cN_{D,j}$ are the
determinants \eqref{eq:det} of the weights $2^j-1$ and $2^{j+1}-3$, so by
\eqref{eq:ratio}, for $j\ge2$,
\[
R_{D,j}=\Bigl(\frac{\gamma_D}{\gamma_B}\Bigr)^{2^j-1}\frac{\cM_{D,j}}{\cM_{B,j}},
\qquad
R^-_{D,j}=\Bigl(\frac{\gamma_D}{\gamma_B}\Bigr)^{2^{j+1}-3}
\frac{\cN_{D,j}}{\cN_{B,j}} .
\]
Substituting gives the first two identities, and \eqref{eq:Cm3} gives the
third.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinate}]
Let $k\ge2$ and $\lambda=2^k\ge4$.  Put $\rho_D=\varphi_D(Y_\infty)$,
$\sigma_D=\varphi_D(Z_+)$, $d_D=(D_e\varphi_D)(Y_\infty)$,
$d^+_D=(D_e\varphi_D)(Z_+)$ and $l_D=d_D/\rho_D$.  The series $\varphi_D$
and $D_e\varphi_D$ are integral and $Y_\infty$, $Z_+$ are formal points, so
$\rho_D,\sigma_D,d_D,d^+_D\in\F_2[[\pi]]$.  By \eqref{eq:table},
Lemma~\ref{lem:derivatives}(c) and $\varphi_B=1$,
\[
v(\rho_0)=4,\quad v(\rho_{-B})=0,\quad\rho_B=1,\qquad
v(l_0)=-2,\quad v(l_{-B})\ge0,\quad l_B=0 .
\]

\emph{Taylor expansion.}  Let $G$ be an integral series and $Y$, $T$ formal
points such that the coordinates of $T$ are $\pi^\mu e+O(\pi^{2\mu})$.
Expanding $G(Y+T)$ in the coordinates $t$ of $T$, the constant term is $G(Y)$,
the linear term is $\sum_it_i(D_iG)(Y)$ with $D_i$ the invariant derivations
dual to the coordinates, and the rest is $O(t^2)$; as the $(D_iG)(Y)$ are
integral, $G(Y+T)=G(Y)+\pi^\mu(D_eG)(Y)+O(\pi^{2\mu})$.  The formal coordinates
are defined over $\F_2$, and $Y_\infty=\pi e+O(\pi^2)$ with $e$ having
coordinates in $\F_2$; so $F^jY_\infty=\pi^{2^j}e+O(\pi^{2^{j+1}})$, and the
same holds for $-F^jY_\infty$, signs being immaterial in characteristic two.
As $Y_j=Y_\infty-F^jY_\infty$ and $Z^-_j=Z_+-F^{j+1}Y_\infty$,
\[
R_{D,k}=\rho_D+\pi^\lambda d_D+O(\pi^{2\lambda}),\qquad
R_{D,k+1}=\rho_D+O(\pi^{2\lambda}),\qquad
R^-_{D,k+1}=\sigma_D+\pi^{4\lambda}d^+_D+O(\pi^{8\lambda}).
\]

\emph{The ratio.}  Since $2\lambda>4\ge v(\rho_D)$, the second expansion gives
$\rho_D/R_{D,k+1}=1+O(\pi^{2\lambda-4})$ and $v(R_{D,k+1})=v(\rho_D)$.  Hence
\[
\frac{R_{D,k}}{R_{D,k+1}}=1+\pi^\lambda l_D\frac{\rho_D}{R_{D,k+1}}+
\frac{O(\pi^{2\lambda})}{R_{D,k+1}}=1+\pi^\lambda l_D+O(\pi^{2\lambda-4}),
\]
the error $\pi^\lambda l_D\,O(\pi^{2\lambda-4})$ having valuation at least
$3\lambda-6\ge2\lambda-4$.  In characteristic two the fourth power is
additive, so
\[
\Bigl(\frac{R_{D,k}}{R_{D,k+1}}\Bigr)^4=1+\pi^{4\lambda}l_D^4+
O(\pi^{8\lambda-16}).
\]

\emph{The sum over classes.}  By Lemma~\ref{lem:moore},
\[
\frac{C_{2+k}(-3)}{C_{B,2+k}(-3)}=\sum_D\bigl(\sigma_D+\pi^{4\lambda}d^+_D+
O(\pi^{8\lambda})\bigr)\bigl(1+\pi^{4\lambda}l_D^4+O(\pi^{8\lambda-16})\bigr).
\]
Multiplying out, the cross terms are $\pi^{8\lambda}d^+_Dl_D^4$, of valuation
at least $8\lambda-8$; $\sigma_D\,O(\pi^{8\lambda-16})$, of valuation at least
$8\lambda-16$; $\pi^{4\lambda}d^+_D\,O(\pi^{8\lambda-16})$; and
$O(\pi^{8\lambda})$ times a factor of valuation at least
$\min(0,4\lambda-8)=0$.  So
\[
\frac{C_{2+k}(-3)}{C_{B,2+k}(-3)}=\sum_D\sigma_D+\pi^{4\lambda}\Bigl(
(D_e\Phi)(Z_+)+\sum_D\sigma_Dl_D^4\Bigr)+O(\pi^{8\lambda-16}).
\]
Here $\sum_D\sigma_D=\Phi(Z_+)=0$, because $\tau(Z_+)=sP\in\Th_*$.  In the
bracket, $(D_e\Phi)(Z_+)$ has valuation $2$ by
Lemma~\ref{lem:derivatives}(c), $\sigma_0l_0^4$ has valuation $6-8=-2$,
$\sigma_{-B}l_{-B}^4$ has valuation at least $0$, and $\sigma_Bl_B^4=0$; so
the bracket has valuation exactly $-2$.  Since $4\lambda-2<8\lambda-16$ for
$\lambda\ge4$,
\[
v\bigl(C_{2+k}(-3)\bigr)=v\bigl(C_{B,2+k}(-3)\bigr)+4\lambda-2=
H_k(-3)+4\cdot2^k-2
\]
by \eqref{eq:vCB}, which holds for $k\ge2$.  Finally
$H_{k+1}(-3)=2^{k+3}-3k-7$ by \eqref{eq:H3}.
\end{proof}

\begin{remark}\label{rem:direct}
A direct computation of $C_d(-3)$ as a sum over all ideals of $A$, through
$d=11$, agrees with Theorem~\ref{thm:ordinate} for $2\le k\le9$, and gives
$v(C_3(-3))=7$.  This is the value of the same formula at $k=1$, a case the
proof above does not cover.
The computation uses \eqref{eq:unit}: since $h=3$,
$\langle I\rangle^{-3}=\pi^{-3d}\alpha_D^{-1}f^{-3}$ needs no cube roots.  The
classes are represented by $D=0$, $R_0-Q_0$ and $R_1-Q_0$, where $Q_0$ is the
place $x=0$ and $R_0$, $R_1$ are the places $x^2+x+1=y=0$ and
$x^2+x+1=y+1=0$; we take $\alpha_0=1$ and $\alpha_D=\beta_i/x^3$ for
$D=R_i-Q_0$, where $\beta_i\in L(6O)$ has divisor $3R_i-6O$.  For each class and each $d\le11$ the
functions $f$ of \eqref{eq:unit} for $D=0$, and the functions
$(x^2+x+1)f\in L((d+4)O)$ for $D\ne0$, are listed by linear algebra on the
monomials $x^iy^j$,
and their number agrees with the coefficient of $u^d$ in
$L(u)/(1-2u)$, where $L$ is the numerator of Lemma~\ref{lem:curvedata}(a).
All functions are expanded in $\F_2[[\pi]]$ modulo $\pi^{4600}$ through the
power series $\xi=\pi^2x$, the root with constant term $1$ of
$\xi^4+\pi^5\xi^2=\xi^5+\pi^8\xi+\pi^{10}$, found by Newton iteration; all the
valuations found are below $4600$ ($C_1(-3)=0$, as there are no ideals of
degree one).
The program and its output are given in
the ancillary files.  These are computations and are not used in the
proofs.
\end{remark}

\section{Weights near the resonance}\label{sec:near}

\begin{proposition}\label{prop:near}
Let $n$ be odd, $n\ne-3$, agreeing with $-3$ in the binary positions $0,\dots,
m-1$ and differing at position $m\ge5$; put $\mu=2^m$, so $n=-3+\mu w$ with
$w\in\Z_2^\times$.  Then for every $k\ge6$ with $H_k(n)<\infty$,
\[
v\bigl(C_{2+k}(n)\bigr)-H_k(n)=
\begin{cases}2^{k+2}-2,& k\le m-2,\\ \mu+2,& k\ge m-1.\end{cases}
\]
\end{proposition}

\begin{proof}
The digit of $n$ at position $m$ is $0$.  So the atoms of $n$ are those of
$-3$ up to $2^{m-1}$, and its next atom is at least $2^{m+1}$; in particular
$H_k(n)=H_k(-3)$ for $k\le m-1$.

\emph{The later side, $k\ge m-1$.}  We have $Z(n)-Z_+=\pi^{\mu}e+O(\pi^{2\mu})$,
so by Lemma~\ref{lem:derivatives}(c) and $\Phi(Z_+)=0$,
$v(\Phi(Z(n)))=\mu+2$.  By \eqref{eq:congruence} and \eqref{eq:Tpsi}, with
$\psi/\psi_B=\Phi\circ\Mv$ and $v(E_B)=\Delta_B=0$, and since $h$ is odd so
that $\gamma_B\in\Ki$ and $\gamma_B^{\,n-n_k}\equiv1$ modulo
$\pi^{\lambda_{k+1}}$,
\begin{equation}\label{eq:CoverA}
\frac{C_{2+k}(n)}{A_{B,k}}=\Phi(Z(n))+O(\lambda_{k+1}-\lambda_k),
\end{equation}
with no error term at the last index of a finite word, by \eqref{eq:Phi}.
For a finite word $n$ with more than $k$ atoms, \eqref{eq:CoverA} holds as
well: the proof of Lemma~\ref{lem:stable} gives
$v\bigl(C_{2+k}(n)-C_{2+k}(n_k)\bigr)\ge H_k+\lambda_{k+1}-\lambda_k$, since
$h$ is odd; by \eqref{eq:Phi}, $C_{2+k}(n_k)/A_{B,k}=\Phi(Z(n_k))$; and
$\Phi(Z(n))-\Phi(Z(n_k))$ has valuation at least
$\ord(Z(n)-Z(n_k))\ge\lambda_{k+1}$, since $\Phi$ is integral.
For $k\ge m-1$ the gap $\lambda_{k+1}-\lambda_k$ is at least
$2^{m+1}-2^{m-1}>\mu+2$, so $v(C_{2+k}(n))=H_k(n)+\mu+2$.

\emph{The earlier side, $6\le k\le m-3$.}  Put $\lambda=2^k$, so $\mu\ge
8\lambda$.  For every ideal, $\langle I\rangle^n-\langle I\rangle^{-3}=
\langle I\rangle^{-3}(\langle I\rangle^{\mu w}-1)$ has valuation at least
$\mu$, so $v(C_{2+k}(n)-C_{2+k}(-3))\ge\mu$.  By Theorem~\ref{thm:ordinate},
$v(C_{2+k}(-3))=8\lambda-3k-6<\mu$, which gives the first line.

\emph{The boundary, $k=m-2\ge6$.}  Now $d=2+k$, $\lambda=2^k$ and $\mu=4\lambda$,
and we must show $v(C_d(n)-C_d(-3))>H_k+\mu-2=v(C_d(-3))$.  For a $1$-unit $U$
we have $U^{\mu w}=1+(U-1)^{\mu}+O((U-1)^{2\mu})$, as $w$ is odd.  For an
ideal of class $D$, $\langle I\rangle-1=\xi_D+\sum_{i<k}t_i\eta_{D,i}$ with
$\eta_{D,i}=\pi^d\gamma_Df_{D,i}$, of valuation $k-i+\delta_{D,i}$, and
$\xi_D=\pi^d\gamma_Df_{D,k}-1$, of valuation at least $1$.  Summing,
\[
C_d(n)-C_d(-3)=\sum_D\Bigl(\xi_D^{\mu}C_{D,d}(-3)+\sum_{i<k}\eta_{D,i}^{\mu}
A^{\mathrm h}_{D,i}\Bigr)+O(\pi^{2\mu}),
\]
where $A^{\mathrm h}_{D,i}$ is the sum of $\langle I\rangle^{-3}$ over the
ideals of class $D$ and degree $d$ with $t_i=1$, an integral element.  The
first terms have valuation at least $\mu+H_k$; those with $i\le k-2$ have
valuation at least $2\mu>H_k+\mu$, since $H_k<4\lambda=\mu$.  For $i=k-1$,
$\eta_{D,k-1}^{\mu}=\pi^{\mu}(1+O(\pi^{\mu}))$.  So it suffices to prove
\begin{equation}\label{eq:hyperplane}
v\Bigl(\sum_DA^{\mathrm h}_{D,k-1}\Bigr)>H_k(-3)-2 .
\end{equation}
Put $b_D=e_{D,k-1}(f_{D,k})u_{D,k-1}$ and $z_D=1/(1+b_D)$.  Counting pole
orders, $v(b_D)=-2^{k-1}(a_{D,k}-a_{D,k-1})=-\lambda/2$, so $v(z_D)=\lambda/2$.
Since $e_{D,k-1}$ is additive, $1/e_{D,k-1}(f_{D,k}+f_{D,k-1})=u_{D,k-1}z_D$,
and \eqref{eq:recip} with \eqref{eq:Cm3} at $k-1$ gives
\[
A^{\mathrm h}_{D,k-1}=\pi^{-3}z_D^2\,C_{D,d-1}(-3)\,(1+t_D),\qquad
t_D=\frac{u_{D,k-1}(1+z_D)}{c_{D,k}},
\]
and by \eqref{eq:vu}, $v(t_{\pm B})=\lambda-2$ and $v(t_0)=\lambda+4$.  From
$e_{D,k}(f_{D,k})=e_{D,k-1}(f_{D,k})(1+b_D)$ we get
$z_D^2/(1+z_D)=u_{D,k}/u_{D,k-1}$.  By Lemma~\ref{lem:moore} and the
expansions in the proof of Theorem~\ref{thm:ordinate} (at levels $k-1$, $k$,
$k+1$),
\[
\frac{u_{D,k}/u_{D,k-1}}{u_{B,k}/u_{B,k-1}}=
\frac{R_{D,k}^3}{R_{D,k+1}R_{D,k-1}^2}=1+\pi^\lambda(l_D+l_D^2)+O(\pi^{2\lambda-8}),
\]
which differs from $1$ by valuation at least $\lambda$ for $D=\pm B$ and at
least $\lambda-4$ for $D=0$.  Writing $z_D/z_B=1+\varepsilon_D$, the identity
$z_D^2/(1+z_D)\div z_B^2/(1+z_B)=(1+\varepsilon_D^2)(1+O(\lambda/2+
v(\varepsilon_D)))$ gives $2v(\varepsilon_D)\ge\min(\lambda,\lambda/2+
v(\varepsilon_D))$ for $D=\pm B$, and the same with $\lambda-4$ for $D=0$; hence
$v(z_D^2/z_B^2-1)\ge\lambda$ for $D=\pm B$ and $\ge\lambda-4$ for $D=0$.  Now
\[
\sum_DA^{\mathrm h}_{D,k-1}=\pi^{-3}z_B^2\Bigl(C_{d-1}(-3)+\sum_D
C_{D,d-1}(-3)\Bigl(\frac{z_D^2}{z_B^2}(1+t_D)-1\Bigr)\Bigr).
\]
In the bracket, $C_{d-1}(-3)$ has valuation $H_{k-1}+2\lambda-2$ by
Theorem~\ref{thm:ordinate} at $k-1\ge5$; the
term $D=0$ has valuation at least $H_{k-1}+6+\lambda-4$ by \eqref{eq:vCB}; and
each of the two terms $D=\pm B$ has valuation exactly $H_{k-1}+\lambda-2$.
All these elements lie in $\Ki=\F_2((\pi))$, where every nonzero element has
leading coefficient $1$, so the two terms $D=\pm B$ cancel at that order.  The
bracket therefore has valuation greater than $H_{k-1}+\lambda-2$, and as
$v(\pi^{-3}z_B^2)=\lambda-3$ and $H_k(-3)=H_{k-1}(-3)+2\lambda-3$, this proves
\eqref{eq:hyperplane}.
\end{proof}

\begin{remark}\label{rem:nonuniform}
For $n$ as in Proposition~\ref{prop:near} with $m\ge9$, the excess is
$2^{k+2}-2>\tfrac13H_{k-1}(n)$ for $6\le k\le m-2$.  So an index from which the
subcurvature estimate holds at $n$ must exceed $m-2$: the estimate holds at
these weights, but not uniformly near $-3$.
\end{remark}

\section{A uniform count on the resonant curve}\label{sec:count}

We keep the curve of Section~\ref{sec:resonant}.  For a formal point $T$ we
use $\ord(T)$ from Section~\ref{subsec:formal}; note $\ord(P)=1$.

\subsection{The two signs}
Put $U_-=(1-s)P$ and $U_+=(1+s)P$.  Neither is zero, since $s\ne\pm1$ on $J$
and $P$ generates $J$.  By Lemma~\ref{lem:endo}, $(F^2+2)(1-s)=Ft(2-t)=0$ and
$(F^2-2F+2)(1+s)=F(t-2)t=0$, so
\begin{equation}\label{eq:quad}
(F^2+2)U_-=0,\qquad (F^2-2F+2)U_+=0,
\end{equation}
and likewise for all multiples of $U_\pm$ by endomorphisms commuting with $s$.
The difference $\pi(s\Xi)-\pi(\Xi)=(y+x^4+x^3)/(y(y+x^2+x))$ has valuation
$2$, and so does $\pi(\overline{s\Xi})-\pi(\Xi)$; as $\iota$ is a formal
immersion with nonzero tangent,
\begin{equation}\label{eq:ordU}
\ord(U_-)=\ord(U_+)=2 .
\end{equation}
Let $\Sigma_+(F)=(1-F+F^2)/(1-F)$ and $\Sigma_-(F)=(1+F^3)/(1-F^4)$ be the
digit series of the words $1011111\cdots$ of $-3$ and $10011001\cdots$ of
$-3/5$; they act on formal points, $1-F$ and $1-F^4$ being formal
automorphisms.

\begin{lemma}\label{lem:signs}
For an odd binary word $n$, finite or infinite, $\Phi(Z(n))=0$ if and only if
$n=-3$.
\end{lemma}

\begin{proof}
$\Phi(Z(n))=0$ means $W(n)=\tau(Z(n))\in\Th_*=\iota(X)$; write $W(n)=
\iota(P')$ with $P'\in X(\Ki)$ reducing to $O$.  Since $n$ is odd and $dF=0$,
the invariant forms pull back along $Z(n)$ as along $P$, so
$W(n)^*\omega=P^*\tau^*\omega$; and $\tau^*=s^*$ on $H^0(X,\Omega^1)$ because
$d\tau=ds$.  Comparing with $\iota(P')^*\omega$ for $\omega=dx$ and $x\,dx$:
\[
dx(P')=dx(\Xi),\qquad x(P')\,dx(P')=(x(\Xi)+1)\,dx(\Xi),
\]
and $dx(\Xi)\ne0$, so $x(P')=x(\Xi)+1$, and $P'\in\{s\Xi,\overline{s\Xi}\}$.
Hence $W(n)=\pm sP=\pm W(-3)$, and $\tau$ being a formal automorphism,
$Z(n)=\pm Z_+$.  If $Z(n)=Z_+$ then $n=-3$ by Lemma~\ref{lem:unique}.

Suppose $Z(n)=-Z_+$.  Apply $1-s$, which commutes with $F$: $\sum
b_aF^aU_-=-\Sigma_+(F)U_-$.  One checks that
$(1-F)(1-F^4)(\Sigma_++\Sigma_-)=G(F)$ with
$G(F)=2-2F+F^2+F^3-2F^4+F^5-F^6$, and $G\equiv0$ modulo $F^2+2$; so
$-\Sigma_+(F)U_-=\Sigma_-(F)U_-$, and by Lemma~\ref{lem:unique} and
\eqref{eq:ordU} the word of $n$ is that of $-3/5$.  Apply $1+s$: we would need
$(\Sigma_++\Sigma_-)(F)U_+=0$.  On $U_+$, $\Sigma_+=-1$ and
$\Sigma_-=(2F-3)/5$ by \eqref{eq:quad}, so this says $(2F-8)U_+=0$.  Since
$F-4$ and $F^2-2F+2$ are coprime over $\Q$, a Bézout relation would give
$cU_+=0$ for a nonzero integer $c$; but a torsion point of the constant
abelian variety $J$ over a field is constant, and $U_+$ is a nonzero formal
point.  So $Z(n)\ne-Z_+$.
\end{proof}

\begin{lemma}\label{lem:complement}
If $n$ is odd and $n\not\equiv-3\pmod{32}$, then $v(\Phi(Z(n)))\le23$.
\end{lemma}

\begin{proof}
\emph{Step 1: $\ord(Z(n)+Z_+)\le16$ for every odd word $n$.}  If not, apply
$1-s$: $\ord\bigl(\sum b_aF^aU_--\Sigma_-(F)U_-\bigr)>16$, and since
$\ord(F^aU_-)=2^{a+1}$, the word of $n$ agrees with that of $-3/5$ in positions
$0,\dots,3$ (Lemma~\ref{lem:unique}).  Apply $1+s$:
$(1+s)(Z(n)+Z_+)=(\Sigma_-+\Sigma_+)(F)U_++O(32)$, the error coming from
positions $a\ge4$.  Now $(\Sigma_-+\Sigma_+)(F)U_+=\tfrac15(2F-8)U_+$.  From
\eqref{eq:quad}, $2X=-M^{-1}F^2X$ for $X$ in the subgroup generated by
$U_+$, so $\ord(2X)=4\ord(X)$; hence $\ord(2FU_+)=16$ and $\ord(8U_+)=128$, so
$\ord((2F-8)U_+)=16$.  Then $\ord((1+s)(Z(n)+Z_+))=16$, contradicting
$\ord(Z(n)+Z_+)>16$.

\emph{Step 2.}  Suppose $v(\Phi(Z(n)))\ge T$ with $T\ge24$.  Near the origin
$\Phi=\epsilon'\cdot(\vt\circ\tau)$, so $v(\vt(W(n)))\ge T$; choosing formal
coordinates $(z_1,\vt)$ with $z_1$ restricting to a parameter of $\iota(X)$,
there is $P'\in X(\Ki)$ reducing to $O$ with $\ord(W(n)-\iota(P'))\ge T$.
Pulling back invariant forms, the differentials (as multiples of $d\pi$)
agree to order $T-1$:
\[
dx(P')\equiv dx(\Xi),\qquad x(P')\,dx(P')\equiv(x(\Xi)+1)\,dx(\Xi)
\pmod{\pi^{T-1}d\pi}.
\]
As $dx(\Xi)$ has order $2$ and $x(P')$ valuation $-2$, we get
$v(x(P')-x(\Xi)-1)\ge T-5$.  Let $y''=y(s\Xi)$; then
$\delta=y(P')-y''$ satisfies $\delta^2+\delta=f(x(P'))-f(x(\Xi)+1)$ with
$f=x^5+x+1$, of valuation at least $T-5-8$, the divided difference of $f$ at
points of valuation $-2$ having valuation at least $-8$.  So one of $\delta$,
$\delta+1$ has valuation at least $T-13$; that is, for the right choice
$Q\in\{s\Xi,\overline{s\Xi}\}$, $v(y(P')-y(Q))\ge T-13$ and
$v(x(P')-x(Q))\ge T-5$.  As $\partial(x^2/y)/\partial x=0$ and
$\partial(x^2/y)/\partial y=x^2/y^2$ has valuation $6$, we get
$v(\pi(P')-\pi(Q))\ge T-7$, hence $\ord(\iota(P')-\iota(Q))\ge T-7$ and
$\ord(\tau(Z(n))\mp\tau(Z_+))\ge T-7$.  As $\tau$ is a formal automorphism,
$\ord(Z(n)\mp Z_+)\ge T-7\ge17$.  The sign $+$ is excluded by Step~1, and the
sign $-$ forces the word of $n$ to agree with that of $-3$ in positions
$0,\dots,4$, that is, $n\equiv-3\pmod{32}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:resonant}}
Let $n$ be odd, and for $k\ge6$ with $H_k(n)<\infty$ put
$e_k=v(C_{2+k}(n))-H_k(n)$.  The preceding results give three cases:
\begin{enumerate}[label=(\roman*)]
\item $n=-3$: $e_k=2^{k+2}-2$ (Theorem~\ref{thm:ordinate});
\item $n\equiv-3\pmod{32}$, $n\ne-3$, first differing at position $m\ge5$:
$e_k=2^{k+2}-2$ for $k\le m-2$ and $e_k=2^m+2$ for $k\ge m-1$
(Proposition~\ref{prop:near});
\item $n\not\equiv-3\pmod{32}$: $e_k=v(\Phi(Z(n)))\le23$ for all $k\ge6$, by
\eqref{eq:CoverA} and Lemma~\ref{lem:complement}, because
$\lambda_{k+1}-\lambda_k\ge\lambda_k\ge2^{k-1}\ge32$.
\end{enumerate}
For $k\ge7$ with $H_{k+1}(n)<\infty$ the second difference of the ordinates
$v_{2+k}=H_k+e_k$ is $\lambda_{k+1}+e_{k+1}-2e_k+e_{k-1}$, by
Lemma~\ref{lem:sorting}.  It is positive where $e$ is constant or equal to
$2^{k+2}-2$.  At the transition $k=m-2$ in case (ii) it equals
$\tfrac{\mu}2+(\mu+2)-2(\mu-2)+(\tfrac\mu2-2)=4$, and at $k=m-1$ it is at
least $2\mu-4>0$, as the atom after $2^{m-1}$ is at least $2\mu$.

For the outgoing slopes, compare with $v_{2+k}/2=(H_k+e_k)/2$.  When
$e_k=2^{k+2}-2$ (cases (i) and (ii) with $k\le m-2$), $\lambda_k=2^k$ and
$(H_k+e_k)/2=4\cdot2^k-(3k+6)/2$, while
$v_{2+k+1}-v_{2+k}=n_{k+1}+e_{k+1}-e_k\ge4\cdot2^k-3$.  At $k=m-1$ in case
(ii), $H_{m-1}(n)<2\mu$, so $(H_k+e_k)/2<\tfrac32\mu+1$, while the outgoing
slope is at least $n_m\ge2\mu$.  When $e_{k}=e_{k+1}\le\lambda_k$ (case (ii)
with $k\ge m$, and case (iii)), $H_k<4\lambda_k$ by Lemma~\ref{lem:sorting},
so $(H_k+e_k)/2<\tfrac52\lambda_k$, while the outgoing slope is
$n_{k+1}\ge\lambda_{k+1}+\lambda_k\ge3\lambda_k$.  By
Lemma~\ref{lem:vertices}, every point of degree $2+k\ge9$ is a vertex, so all
edges after degree nine have horizontal length one.

If $n=2^rn'$ with $n'$ odd, then $C_d(n)=C_d(n')^{2^r}$, which multiplies all
ordinates by $2^r$ and preserves horizontal lengths.  If $n=0$, then
$Z_0(u)$ is the reduction modulo $2$ of the numerator of the zeta function of
$X$, because the number of ideals of degree $d$ is the coefficient of $u^d$
in that numerator divided by $1-2u$; here $Z_0=1$.  Since $h=3$ is odd,
$\Kh=\F_2((\pi))$.  This proves the first assertion of
Theorem~\ref{thm:resonant}.

For the second, Lemma~\ref{lem:signs} and \eqref{eq:Tpsi} show that among odd
infinite words $\cT(n)=0$ exactly for $n=-3$; Theorem~\ref{thm:dichotomy} and
Proposition~\ref{prop:counterexample} then show that the subcurvature
estimate fails at an odd infinite word exactly when $n=-3$.
For $n=2^rn'$ we have $Z(n)=F^rZ(n')$, hence $W(n)=F^rW(n')$, and
$W(n)\in\Th_*$ if and only if $W(n')\in\Th_*$ because $\Th_*$ is defined over
$\F_2$; so Theorem~\ref{thm:dichotomy} applied to $n$ itself shows that the
estimate fails at $n$ exactly when it fails at $n'$.  \qed

\section{Genus at most two}\label{sec:genus2}

In this section $q=2$ and $X$ has genus $g\le2$, with marking $\infty$.

\subsection{A uniform cutoff in the absence of resonance}

\begin{lemma}\label{lem:uniform}
Let $g\ge1$, and suppose that $W(n)\notin\Th_*$ for every odd $n\in\Z_2$,
finite or infinite.  Then there is $N$ such that for every $n\in\Z_2$ all
edges of the Newton polygon of $Z_n$ after degree $N$ have horizontal length
one.
\end{lemma}

\begin{proof}
The map $n\mapsto Q(n)$ is continuous on the compact set of odd $2$-adic
integers, and $\psi(Q(n))\ne0$ there by hypothesis, since $\psi$ is a local
equation of $M^*\Th_*$.  As $v\circ\psi\circ Q$ is locally constant where
$\psi\circ Q$ does not vanish, it is bounded: $v(\psi(Q(n)))\le U_X$ for all
odd $n$.  For a finite prefix $n_k$ with $k\ge g$ atoms, \eqref{eq:prefix},
\eqref{eq:ratio} and \eqref{eq:vA} give
\[
v\bigl(C_{g+k}(n_k)\bigr)-H_k=\Delta_B(n)+v(\psi(Q(n_k)))-v(\psi_B(Q(n_k)))
\le c_X\lambda_g+U_X ,
\]
with $c_X=\sum_i\delta_{B,i}$, because $\psi_B$ is integral.  For the weight
$n$ itself, the proof of Lemma~\ref{lem:stable} shows
$v\bigl(C_{g+k}(n)-C_{g+k}(n_k)\bigr)\ge H_k+\min(\lambda_{k+1}/P_h,
\lambda_{k+1}-\lambda_k)$, the first term coming from
$\gamma_D^{\,n-n_k}\equiv1$ modulo $\pi^{\lambda_{k+1}/P_h}$.  Choose $K_X\ge
g+2$ with
\begin{equation}\label{eq:KX}
2^{K_X-g}>8P_h(U_X+c_X+1).
\end{equation}
Since $\lambda_k\ge2^{k-g}\lambda_g$, for $k\ge K_X$ we get
$0\le e_k(n)\le(U_X+c_X)\lambda_g$.  Then the second differences
$\lambda_{k+1}+e_{k+1}-2e_k+e_{k-1}\ge\lambda_{k+1}-2(U_X+c_X)\lambda_g$ are
positive for $k>K_X$, and the outgoing slope $n_{k+1}+e_{k+1}-e_k\ge
H_k-(U_X+c_X)\lambda_g$ exceeds $(H_k+(U_X+c_X)\lambda_g)/2$, because
$n_{k+1}\ge H_k$ by Lemma~\ref{lem:sorting} and $H_k\ge\lambda_k>
3(U_X+c_X)\lambda_g$.  Lemma~\ref{lem:vertices} applies from degree
$g+K_X+1$ on.  Even weights reduce to odd ones by $C_d(2^rn')=
C_d(n')^{2^r}$, and $Z_0$ is a polynomial of degree at most $2g$.
\end{proof}

\subsection{The elementary cases}\label{sec:elementary}
\emph{Genus zero.}  Here $h=1$, $\delta=0$ and $C_k(n)=A_{0,k}$ up to terms of
higher valuation, with $v(C_k(n))=H_k(n)$ for every $k$; by
Lemma~\ref{lem:sorting} and Lemma~\ref{lem:vertices} all edges have length
one.  This is the theorem of Wan, Diaz-Vargas, Poonen and Sheats for
$\F_2[\theta]$ \cite{Wan,DiazVargas96,Sheats}.

\emph{Class number one.}  If $h=1$ there is one class, $D=0$.  With
$c_i=k-i+\delta_{0,i}$ and $c_k:=0$, Abel summation gives
$\sum_{i<k}c_ia_i=\sum_{a=1}^k(c_{a-1}-c_a)S_a$, where $S_a=\sum_{i<a}a_i$,
and every weight $c_{a-1}-c_a=1+\delta_{0,a-1}-\delta_{0,a}$ is at least $1$,
since $\delta_{0,a}\le\delta_{0,a-1}$.  As $S_a$ is a sum of at least $a$
distinct atoms, $S_a\ge n_a$, with equality only if the first $a$ bins hold
exactly $\lambda_1,\dots,\lambda_a$; equality for every $a$ forces the
allocation of Lemma~\ref{lem:sorting}.  So the term of least valuation in
\eqref{eq:allocation} is unique, and
\[
v\bigl(C_{g+k}(n)\bigr)=H_k(n)+\Delta_0(n)\qquad(k\ge g).
\]
The excess is constant and at most $c_X\lambda_g$, and the argument of
Lemma~\ref{lem:uniform} with $U_X=0$ gives a uniform cutoff.  In genus one
this case contains the curve of Böckle \cite{Boeckle} and in genus two the
curve $y^2+y=x^5+x^3+1$.

\emph{Genus one.}  Here $\Th$ is a point, so $\Th_*$ is a point $c\in H$.  If
$W(n)=c$ for an odd word, then $W(n)$ is constant and so is
$\Mv W(n)=MZ(n)$; but $(MZ(n))^*\omega=Z(n)^*\omega=P^*\omega\ne0$ for the
invariant form $\omega$, because $dM=1$, $dF=0$ and $n$ is odd.  So there is no
resonance, and Lemma~\ref{lem:uniform} applies.

\emph{Genus two with $h-N_1$ odd, $N_1=\#X(\F_2)$.}  A class $D\in H$ is
non-generic, that is, $\ell(D+\infty)>0$, exactly when $D=Q-\infty$ for some
$Q\in X(\F_2)$, so there are $N_1$ such classes.  A generic class has
$\ell(D+2\infty)=1$ (otherwise $D\sim K_X-2\infty$ and $\ell(D+\infty)=
\ell(K_X-\infty)=1$), hence pole sequence $2,3,4,\dots$ and $\Delta_D=0$; a
non-generic class has $a_{D,0}\le1$, so $\Delta_D\ge\lambda_1>0$.  Every
nonzero element of $\Ki$ and every $1$-unit has leading coefficient $1$, so by
\eqref{eq:congruence} $\pi^{-H_k}C_{g+k}(n)$ is congruent to $h-N_1$ modulo
elements of positive valuation, for every infinite word and every $k\ge2$;
with \eqref{eq:prefix}, the same holds for finite words.  If $h-N_1$ is odd,
then $v(C_{2+k}(n))=H_k(n)$ for every $k\ge2$ with $H_k(n)<\infty$, and
Lemmas~\ref{lem:sorting} and~\ref{lem:vertices} give the conclusion from
degree five on.

\begin{remark}
The number of ideals of degree two is congruent to $h-N_1$ modulo $2$, and is
the coefficient of $u^2$ in the numerator of the zeta function modulo $2$.  By
\S\ref{subsec:branch} below and \cite[Lemma~2.6, p.~712]{PriesZhu}, $h-N_1$ is odd
exactly when $X$ has three branch points, that is, exactly when $X$ is
ordinary.  These curves are covered by
\cite[Theorem~1.5]{KMU}; the short argument above is included for
completeness.
\end{remark}

\subsection{Branch configurations}\label{subsec:branch}
The canonical map exhibits $X$ as a separable double cover of $\mathbb P^1$
over $\F_2$, given by an Artin--Schreier equation $y^2+y=R(x)$ whose
geometric poles of odd orders $m_i$ satisfy $\sum_i(m_i+1)=6$; so there are
one, two or three geometric branch points.  Every nonzero point of
$J[2](\overline\F_2)$ is a difference of two distinct branch points, and the
$p$-rank of $J$ is the number of branch points minus one.  The parity of $N_1$
is that of the number of rational branch points.
These are the Riemann--Hurwitz and Deuring--Shafarevich formulas for
Artin--Schreier curves \cite[Lemma~2.6, p.~712]{PriesZhu}; the differences of branch
points are $2$-torsion because $\divv\bigl((x-x_i)/(x-x_j)\bigr)=2P_i-2P_j$,
and nonzero because $g>0$, so they exhaust $J[2](\overline\F_2)\setminus0$,
which has $2^{r-1}-1$ elements for $r\le3$ branch points.  In the three-branch
case Frobenius permutes the branch points as $(1,1,1)$, $(1,2)$ or $(3)$,
giving $(h,N_1)\equiv(0,1),(0,1),(1,0)\bmod 2$.
\begin{itemize}
\item One branch point: $J[2](\overline\F_2)=0$, so $h$ is odd; the branch
point is rational, so $N_1$ is odd.
\item Two branch points: their pole orders $1$ and $3$ differ, so both are
rational, their difference is a rational point of order two, $h$ is even and
$N_1$ is even.
\item Three branch points: $h$ is even exactly when Frobenius fixes a branch
point, and in all three Frobenius types $h-N_1$ is odd.
\end{itemize}
So $h-N_1$ is even exactly in the one- and two-branch cases, which remain.

\subsection{Two branch points: no resonance}
Here $J$ has $p$-rank one.  $V$ has degree four, and it is not étale, since
$\ker V\subset J[2]$ would otherwise give four geometric points of order
dividing two; so $dV$ is singular.  As $h$ is even, $\ker\Mv$ has an
infinitesimal part, so $d\Mv=1-dV$ is singular too; it is not zero, since
then $dV=1$.  Hence $\rank(d\Mv)=1$.

Suppose $W(n)\in\Th_*$ for an odd word.  The curve $\Th_*$ is a translate of
the Abel curve, and the restriction of invariant forms to it is an
isomorphism onto its regular differentials; a nonzero form in the image of
$(\Mv)^*$ therefore restricts nontrivially, so $\Mv$ restricted to $\Th_*$ is
generically separable onto its image $\Mv(\Th_*)$.  The point $\Mv W(n)=
MZ(n)$ of $\Mv(\Th_*)$ is a $\Ki$-point that is not constant, hence a generic
point, over which the fibre is étale; so $W(n)$, which is purely inseparable
over $\Ki$, lies in $J(\Ki)$.  Take $\omega\ne0$ with $(\Mv)^*\omega=0$.
Then $(MZ(n))^*\omega=W(n)^*(\Mv)^*\omega=0$, but $(MZ(n))^*\omega=
P^*\omega\ne0$.  So there is no resonance, and Lemma~\ref{lem:uniform} applies.

\subsection{One branch point: reduction to four curves}
After a change of coordinate over $\F_2$ moving the branch point to $x=\infty$
and Artin--Schreier reduction, $X$ is
\begin{equation}\label{eq:normalform}
y^2+y=x^5+ax^3+bx+c,\qquad a,b,c\in\F_2,
\end{equation}
with $O$ the point above $x=\infty$, a rational Weierstrass point.  The
substitution $x\mapsto x+1$ changes $(a,b,c)$ to $(a,b,c+1+a+b)$.  Here $h$
is odd, $\Th=\iota_O(X)+(\infty-O)$, so $\{\Th_D\}$ is the set of
$H$-translates of the symmetric divisor $\iota_O(X)$ and
$\Th_*=\iota_O(X)$ by Theorem~\ref{thm:duallang}, for every marking $\infty$.

The forms $dx$ and $x\,dx$ form a basis of $H^0(X,\Omega^1)$, with
$\mathcal C(dx)=0$ and $\mathcal C(x\,dx)=dx$.  The Verschiebung acts on
invariant forms through the Cartier operator \cite[proof of Theorem~4.4,
p.~110; Theorem~5.10 and Corollary~5.11, pp.~126--131]{Oda},
so $(d\Mv)^*=1-\mathcal C$ and, as $\mathcal C^2=0$ and $dM=1$,
\[
\tau^*(dx)=dx,\qquad \tau^*(x\,dx)=x\,dx+dx .
\]
If $W(n)=\iota_O(P')$ for an odd word, the comparison of pullbacks in the
proof of Lemma~\ref{lem:signs} gives
\begin{equation}\label{eq:xshift}
x(P')=x(\Xi)+1 .
\end{equation}
If $\infty\ne O$, then $x(\Xi)$ is integral at the marking while $x(P')$ has a
pole, since $P'$ reduces to $O$; so there is no resonance.  If $\infty=O$,
then with $f(x)=x^5+ax^3+bx+c$,
\[
f(x+1)-f(x)=\bigl(x^2+(1+a)x\bigr)^2+\bigl(x^2+(1+a)x\bigr)+1+a+b,
\]
so $w=y(P')+y(\Xi)+x(\Xi)^2+(1+a)x(\Xi)$ satisfies $w^2+w=1+a+b$ in
$\F_2((\pi))$.  As $w^2+w=1$ has no solution there, a resonance needs
$1+a+b=0$, and then $P'\in\{s\Xi,\overline{s\Xi}\}$ for the automorphism
$s(x,y)=(x+1,\ y+x^2+(1+a)x)$, so $W(n)=\pm sP$.  For $a=0$, $s^2=1$; for
$a=1$, $s^2$ is the hyperelliptic involution, which acts as $[-1]$ on $J$.
The four curves with $1+a+b=0$ are:
\begin{center}
\begin{tabular}{ccccc}
$(a,b,c)$ & equation & $N_1$ & $\#X(\F_4)$ & $h$\\ \hline
$(0,1,1)$ & $y^2+y=x^5+x+1$ & $1$ & $9$ & $3$\\
$(0,1,0)$ & $y^2+y=x^5+x$ & $5$ & $9$ & $15$\\
$(1,0,1)$ & $y^2+y=x^5+x^3+1$ & $1$ & $5$ & $1$\\
$(1,0,0)$ & $y^2+y=x^5+x^3$ & $5$ & $5$ & $13$
\end{tabular}
\end{center}
Here $h=L(1)=5+3a_1+a_2$, where $L(u)=1+a_1u+a_2u^2+2a_1u^3+4u^4$ is the
numerator of the zeta function, $a_1=N_1-3$ and $2a_2=\#X(\F_4)-5+a_1^2$.
The first is the resonant curve (Theorem~\ref{thm:resonant}) and the third has
class number one (Section~\ref{sec:elementary}).

\subsection{\texorpdfstring{The quadratic twist, $h=15$}{The quadratic twist, h = 15}}
For $y^2+y=x^5+x$, which is the quadratic twist of the resonant curve by the
hyperelliptic involution, Frobenius becomes $-F$ on the common Jacobian over
$\F_4$ while $s$ is unchanged, so $F+V=-(1+s)$; the point count $N_1=5$
confirms the trace $-2$.  With $U_\mp=(1\mp s)P$,
\[
(F^2+2)U_-=0,\qquad (F^2+2F+2)U_+=0 .
\]
A resonance $W(n)=\pm sP$ means $MZ(n)=\pm\Mv sP$.  On $U_-$, where $s=-1$
and $V=-F$, this reads $(1-F)\Sigma(F)U_-=\mp(1+F)U_-$ for the digit series
$\Sigma$ of $n$, which by Lemma~\ref{lem:unique} forces $\Sigma=\Sigma_+$ for
the sign $+$ and $\Sigma=\Sigma_-$ for the sign $-$, exactly as in
Lemma~\ref{lem:signs}.  On $U_+$, where $s=1$, $V=-2-F$ and $\Mv=3+F$: for
$\Sigma_+$, $(1-F)\Sigma_+(F)=-3F-1$, which differs from $3+F$ by $4(1+F)$;
for $\Sigma_-$, $F^4=-4$ and $F^3=2F+4$ give $5(1-F)\Sigma_-(F)=9+F$, which
differs from $-5(3+F)$ by $24+6F$.  Both $1+F$ and $4+F$ are coprime to
$F^2+2F+2$ over $\Q$, so neither difference kills the nonzero formal point
$U_+$.  There is no resonance, and Lemma~\ref{lem:uniform} applies.

\subsection{\texorpdfstring{The curve with $h=13$}{The curve with h = 13}}
For $y^2+y=x^5+x^3$, the counts give the Frobenius polynomial
\[
F^4+2F^3+2F^2+4F+4=0,\qquad t^2+2t-2=0\quad(t=F+V).
\]
The quartic is irreducible over $\Q$ and has no real roots, so $\Q(F)$ is a
quartic CM field and $\End(J)\otimes\Q=\Q(F)$ by Tate's theorem
\cite[Theorem~2(c), p.~140]{Tate}.
The automorphism $s(x,y)=(x+1,y+x^2)$ satisfies $s^2=-1$, so $s=\pm s_0$ with
\[
s_0=F^2+t+1=\tfrac12(F-V)t=-\tfrac12F^3-1,\qquad s_0^2=-1,\qquad
\Mv s_0=2F^2+F+2V+1=-F^3-F-3 .
\]
If $W(n)=\pm sP$, then $MZ(n)=\pm\Mv sP$ is algebraic over $K$, and so is
$Z(n)$, since $M$ is finite; by Lemma~\ref{lem:christol}, applied
with $A_0=J$ and $R=P=\iota(\Xi)\in J(K)$, of order $\ord(P)=1$, the word of $n$ is
eventually periodic, so its digit series is $\Sigma(F)=G_0(F)/(1-F^j)$ with
$G_0\in\Z[F]$.  Clearing the denominator gives an identity of endomorphisms,
because the Abel image of the generic point generates $J$; so in
$\cO_j=\Z[F][(1-F^j)^{-1}]\subset\Q(F)$,
\[
(1-F)\Sigma(F)=\varepsilon(-F^3-F-3),\qquad\varepsilon=\pm1 .
\]
Since $1-F^j\equiv1$ modulo $F$, we have $\cO_j/F\cO_j=\Z[F]/(F)=\Z/4$.  Let
$\Sigma_i=\sum_{a\ge0}b_{i+a}F^a\in\cO_j$ be the tails and
$B_i=(1-F)\Sigma_i$.  Then $B_i\equiv\Sigma_i\equiv b_i$ modulo $F$, and
$B_{i+1}=(B_i-b_i(1-F))/F$.  So the residues of all $B_i$ in $\Z/4$ must lie
in $\{0,1\}$.  For $\varepsilon=-1$, $B_0=F^3+F+3$ has residue $3$.  For
$\varepsilon=+1$, $B_0=-F^3-F-3$ has residue $1$, so $b_0=1$ and, using
$4/F=-(F^3+2F^2+2F+4)$, $B_1=F^3+F^2+2F+4$, with residue $0$; then
$B_2=-F^3-F^2-F-2$, with residue $2$.  Both signs are impossible, there is no
resonance, and Lemma~\ref{lem:uniform} applies.

\subsection{Proof of Theorem~\ref{thm:main}}
Genus zero and class number one are treated in Section~\ref{sec:elementary},
genus one there as well, and in genus two the case $h-N_1$ odd there too.
Otherwise $X$ has one or two branch points.  With two, or with one and a
marking $\infty\ne O$, or with one and $1+a+b=1$, there is no resonance, and
Lemma~\ref{lem:uniform} gives $N_X$.  The four curves with $1+a+b=0$ and
$\infty=O$ are the resonant curve, with $N_X=9$ by
Theorem~\ref{thm:resonant}, the twist and the curve with $h=13$, which have
no resonance, and a curve of class number one.  In every case the zeros
beyond the bound are simple, with distinct absolute values, in $\Kh$, by the
Newton polygon theorem over $\Kh$.

For infinite words, in every non-resonant case $\cT(n)\ne0$ for all odd $n$
by \eqref{eq:Tpsi}, that is, $W(n)\notin\Th_*$; this holds also for even
$n=2^rn'$, since $W(n)=F^rW(n')$ and $\Th_*$ is defined over $\F_2$, as in
the proof of Theorem~\ref{thm:resonant}.  In the elementary cases the excess
is constant.  So the subcurvature estimate holds.  On the
resonant curve it fails exactly at $n=-3\cdot2^r$
(Theorem~\ref{thm:resonant}), and there the ordinates are $2^r$ times those of
Theorem~\ref{thm:ordinate}.  The resonant marked curve is unique up to
isomorphism, since $X(\F_2)=\{O\}$ and the four curves in the table are
pairwise non-isomorphic.  \qed

\section{Prime fields}\label{sec:prime}

Let $q=p$ be prime and $d_0=p-1$, and let $n\in\Z_p$ be an infinite word.  List
its atoms as $\lambda_1\le\lambda_2\le\cdots$; each value occurs at most $d_0$
times.  Put
\[
T_k=\sum_{j\le d_0k}\lambda_j,\qquad w_k=T_k-T_{k-1},\qquad
G_k=\bigl(1-\tfrac1p\bigr)\lambda_{d_0k+1}.
\]

\begin{lemma}\label{lem:primesort}
For $k\ge g$ and every class $D$, the minimum of
$\sum_{i<k}(k-i+\delta_{D,i})a_i$ over the allocations of
\eqref{eq:allocation} is attained exactly by the allocations whose required
bin $i$ holds the multiset of values of the block
$\lambda_{d_0i+1},\dots,\lambda_{d_0(i+1)}$; their total coefficient is a
scalar $\kappa_k(n)\in\F_p^\times$ independent of $D$.  Moreover
$H_k(n)=\sum_{a=1}^kT_a$, $H_{k+1}-2H_k+H_{k-1}=w_{k+1}$, and every allocation
whose required bins do not hold, as a multiset of values, the first $d_0k$
atoms has $W_k\ge H_k+G_k$.
\end{lemma}

\begin{proof}
Each required bin holds a positive multiple of $d_0$ atoms.  Write
$W_k(\mathbf a)=\sum_{a=1}^kS_a$, where $S_a$ is the total of the first $a$
bins; $S_a$ involves at least $d_0a$ atoms, so $S_a\ge T_a$, and $W_k\ge
\sum_aT_a$, with equality exactly for the block allocation.
With $c_i=k-i+\delta_{D,i}$ and $c_k:=0$, Abel summation gives
$\sum_{i<k}c_ia_i=\sum_{a=1}^k(c_{a-1}-c_a)S_a$, and every weight
$c_{a-1}-c_a=1+\delta_{D,a-1}-\delta_{D,a}$ is at least $1$, since
$\delta_{D,a}\le\delta_{D,a-1}$.  So the cost with pole defects is minimized
exactly when $S_a=T_a$ for every $a$, that is, by the block allocations, with
minimum $H_k+\sum_{i<k}\delta_{D,i}w_{i+1}$.  Their coefficient is the product of the signs $(-1)^k$
and of multinomial coefficients that depend only on how the digits of $n$ are
split among the blocks, nonzero by Lucas.  If the required multiset $\mathcal
R$ is not the multiset $\mathcal R_0$ of the first $d_0k$ atoms, either
$\mathcal R$ has more than $d_0k$ atoms and $S_k\ge T_k+\lambda_{d_0k+1}$, or it
has $d_0k$ atoms and then every value in $\mathcal R\setminus\mathcal R_0$ is
a power of $p$ at least $\lambda_{d_0k+1}$ and strictly larger than every
value in $\mathcal R_0\setminus\mathcal R$, so the exchange costs at least
$(1-\tfrac1p)\lambda_{d_0k+1}$.  In both cases $W_k-H_k\ge S_k-T_k\ge G_k$.
\end{proof}

Let $A_{D,k}(T_k)=C_{D,g+k}(T_k)$ be the class coefficient at the finite
weight $T_k$, and put
\begin{equation}\label{eq:EDprime}
E_{D,k}=\frac{\pi^{-H_k}\gamma_D^{-T_k}}{\kappa_k(T_k)}A_{D,k}(T_k).
\end{equation}
By Lemma~\ref{lem:primesort}, $v(E_{D,k})=\sum_{i<g}\delta_{D,i}w_{i+1}$ for
$k\ge g$.

\begin{lemma}\label{lem:primestable}
For $k\ge g$, $v(E_{D,k+1}-E_{D,k})\ge G_k$, so $E_{D,k}\to E_D(n)$ with
$v(E_D(n)-E_{D,k})\ge G_k$, and
\begin{equation}\label{eq:primelimit}
\frac{\pi^{-H_k}C_{g+k}(n)}{\kappa_k(n)}\equiv\cT(n):=\sum_D\gamma_D^{\,n}
E_D(n)\pmod{\{v\ge G_k\}} .
\end{equation}
\end{lemma}

\begin{proof}
At the weight $n$, the allocations whose required multiset is $\mathcal R_0$
share the residual and differ only in how $\mathcal R_0$ is distributed; their
multinomial coefficients factor through the binomial coefficient selecting
$\mathcal R_0$ from the digits of $n$, which is the ratio
$\kappa_k(n)/\kappa_k(T_k)$.  Hence their sum is
$\kappa_k(n)\kappa_k(T_k)^{-1}u_{D,k}^{\,n-T_k}A_{D,k}(T_k)$, and
$u_{D,k}^{\,n-T_k}=\gamma_D^{\,n-T_k}(1+O(\lambda_{d_0k+1}))$ because $n-T_k$
is a sum of atoms of value at least $\lambda_{d_0k+1}$.  All other allocations
have excess at least $G_k$ by Lemma~\ref{lem:primesort}.  This gives
$\pi^{-H_k}C_{D,g+k}(n)/\kappa_k(n)\equiv\gamma_D^{\,n}E_{D,k}$ modulo $G_k$.

For the comparison of $E_{D,k+1}$ with $E_{D,k}$, consider the weight
$T_{k+1}$ with $k+1$ required bins, each of which then holds exactly $d_0$
atoms.  If the first $k$ bins do not hold $\mathcal R_0$, the prefix
argument of Lemma~\ref{lem:primesort} gives excess at least $G_k$.  If they
do, the last bin holds the last block, of total $w_{k+1}$; the common
multinomial scalar cancels in the normalization, and since $H_{k+1}=H_k+
T_k+w_{k+1}$ and $a_{D,k}=g+k$, the normalized sum of these terms is
$E_{D,k}(\pi^{g+k}f_{D,k})^{w_{k+1}}=E_{D,k}(1+O(\lambda_{d_0k+1}))$.  So
$v(E_{D,k+1}-E_{D,k})\ge G_k$; as $G_k$ is nondecreasing and tends to
infinity, the limit exists with the stated rate, and \eqref{eq:primelimit}
follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
If $\cT(n)\ne0$, then by \eqref{eq:primelimit} $v(C_{g+k}(n))-H_k(n)=
v(\cT(n))$ as soon as $G_k>v(\cT(n))$.  Suppose $\cT(n)=0$, so the excess is
at least $G_k$.  Let $\Lambda=\lambda_{d_0(k-1)}$ be the largest atom in
$T_{k-1}$.  The $i$-th largest of these atoms ($i\ge0$) has value at most
$\Lambda p^{-\lfloor i/d_0\rfloor}$ and coefficient
$1+\lfloor i/d_0\rfloor$ in $H_{k-1}=\sum_{a<k}T_a$, so
\[
H_{k-1}\le d_0\Lambda\sum_{j\ge0}(j+1)p^{-j}=\frac{p^2}{p-1}\Lambda .
\]
The index $d_0k+1$ exceeds $d_0(k-1)$ by $p$, and at most $d_0$ atoms share
the value $\Lambda$, so $\lambda_{d_0k+1}\ge p\Lambda$ and $G_k\ge(p-1)\Lambda
\ge\bigl(\tfrac{p-1}p\bigr)^2H_{k-1}\ge\tfrac49H_{k-1}$ for $p\ge3$.  For
$p=2$, Corollary~\ref{cor:twoways} gives the excess bound
$\lambda_{k+1}-\lambda_k>\tfrac12H_{k-1}$.
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}